\pdfoutput=1
\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dd}{\,\mathrm{d}}

\begin{document}

\title[Carleson Measures for Classical Analytic Besov Spaces]{Carleson Measures for the Besov Space}

\author{Wujun Cao, Songxiao Li, Mengmeng Zhou and Xiangling Zhu}
	
 \address{Wujun Cao: Department of Mathematics, Shantou University, 515063, Shantou, Guangdong, P.R. China.}
\email{24wjcao@stu.edu.cn}

\address{Songxiao Li\\   Department of Mathematics, Shantou University, Shantou 515063, Guangdong, P.R. China.  }
\email{jyulsx@163.com}

 \thanks{Corresponding author: Songxiao Li.}

\address{Mengmeng Zhou\\   Department of Mathematics, Shantou University, Shantou 515063, Guangdong, P.R. China.  }
\email{25mmzhou@stu.edu.cn}

\address{Xiangling Zhu\\  University of Electronic Science and Technology of China, Zhongshan Institute, Zhongshan 528402, Guangdong, P.~R.~China}
\email{jyuzxl@163.com}

\subjclass[2020]{Primary 30H25, 46E15; Secondary 31C15, 47B38.}
\keywords{Classical analytic Besov space, Carleson measure,  narrow Carleson box,  Volterra integration operator.}

\begin{abstract}
Let $1 < p < \infty$ and $0 < q < \infty$. We study bounded and compact embeddings of the analytic Besov space $B_p$ into $L^q(\D, \mu)$ for a finite positive Borel measure $\mu$ on $\D$. Using narrow Carleson boxes and the Poisson and Cauchy potentials of $\mu$, we give  characterizations for $q = p$, $0 < q < p$, and $p < q < \infty$. We also characterize bounded and compact Volterra integration operators $T_g : B_p \to B_q$ and bounded multiplication operators $M_g : B_p \to B_p$.
\end{abstract}

\maketitle

\section{Introduction}

Let $\D = \{z \in \C : |z| < 1\}$ be the unit disc, $\T = \partial\D$ be the unit circle, and $\dd A(z) = \pi^{-1}\dd x\dd y$ the normalized area measure on $\D$. For $1 < p < \infty$, the analytic Besov space $B_p$ consists of all analytic functions $f$ on $\D$ such that
\[
  \|f\|_{B_p}^p = |f(0)|^p + \int_{\D} |f'(z)|^p (1 - |z|^2)^{p - 2} \dd A(z) < \infty.
\]
For $p = 2$, $B_2 = \mathcal{D}$ is the  Dirichlet space; see \cite{Zhu07} for basic properties of $B_p$.

Fix a finite positive Borel measure $\mu$ on $\D$ and $0 < q < \infty$, and let $J_\mu : B_p \to L^q(\D, \mu)$ be the inclusion $J_\mu f = f$. We call $\mu$ a $q$-Carleson measure for $B_p$ if $J_\mu$ is bounded, meaning
\[
  \left(\int_{\D} |f(z)|^q \dd\mu(z)\right)^{1/q} \le C \|f\|_{B_p}, \qquad f \in B_p.
\]
We call $\mu$ a vanishing $q$-Carleson measure for $B_p$ if $J_\mu$ is compact. When $0 < q < 1$, we equip $L^q(\D, \mu)$ with the metric
\[
  d_q(f, g) = \int_{\D} |f - g|^q \dd\mu.
\]

For $B_2 = \mathcal{D}$ and $q = 2$, Stegenga \cite{Ste80} showed that Carleson box condition fails to give boundedness, and characterized $2$-Carleson measures via logarithmic capacity on finite unions of arcs in $\T$. For $1 < p \le q < \infty$, Arcozzi, Rochberg, and Sawyer \cite{ARS02, ARS06} obtained integral box-intersection conditions and discrete Hardy inequalities on a Bergman tree; a shorter tree proof appears in \cite{ARS07}, and a survey for $\mathcal{D}$ is given in \cite[Section 3.2]{ARSW11}. When $p < q$, this reduces to a  logarithmic Carleson condition \cite{ARS02, GP06}.

For $1 < q < p$, Arcozzi \cite{Arc05} gave a Wolff-type potential characterization. General $L^p$--$L^q$ embedding inequalities for positive kernels, including $0 < q < 1$, were studied by Cascante, Ortega, and Verbitsky \cite{COV06}; related pointwise kernel inequalities appear in Kalton and Verbitsky \cite{KV99}.

In this paper we characterize the boundedness and compactness of $J_\mu : B_p \to L^q(\D, \mu)$ on $\D$ for all $1 < p < \infty$ and $0 < q < \infty$. Denote by $d(x, y)$ the distance on $\R/(2\pi\Z)$. Given $x \in \R/(2\pi\Z)$ and $h > 0$, we define
\[
  S(x, h) =
  \begin{cases}
    \bigl\{ w \in \D : 1 - |w| \le h,\; d(\arg w, x) \le \frac{\pi h}{16} \bigr\}, & 0 < h \le 1/4, \\
    \D, & h > 1/4.
  \end{cases}
\]
For an arc $I \subset \T$ with center $e^{ix}$, write $|I| \in (0, 1]$ for its normalized length with $|\T| = 1$ and put $S(I) = S(x, |I|)$. Finally, set $S_z = S(\arg z, 1 - |z|)$ for $z \in \D \setminus \{0\}$ and $S_0 = \D$.
For a finite positive Borel measure $\nu$ on $\D$, define its Poisson and absolute Cauchy potentials by
\[
  (\mathcal{P}\nu)(z) = \int_{\D} \frac{1 - |z|^2}{|1 - \bar z w|^2} \dd\nu(w),
  \qquad
  (\mathcal{C}\nu)(z) = \int_{\D} \frac{\dd\nu(w)}{|1 - \bar z w|},
  \qquad z \in \D.
\]

In Theorem~\ref{thm:main-analytic}, the main new characterizations are the potential criteria for boundedness and compactness in the ranges $q = p$ and $0 < q < p$. For $p < q < \infty$, the Carleson condition is known \cite{ARS02, GP06}; we include the logarithmic test-function conditions \eqref{eq:main-super-0}--\eqref{eq:main-super-comp} here for completeness.

\begin{theorem}\label{thm:main-analytic}
Let $1 < p < \infty$, $0 < q < \infty$, and let $\mu$ be a finite positive Borel measure on $\D$.
\begin{enumerate}
  \item Suppose $q = p$. Then $J_\mu : B_p \to L^p(\mu)$ is bounded if and only if
  \begin{equation}\label{eq:main-qp-sweep}
    \sup_{a \in \D} \frac{1}{(\mathcal{P}\mu)(a)} \int_{\D} \frac{1 - |a|^2}{|1 - \bar a z|^2} \bigl(\mathcal{P}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty,
  \end{equation}
  or equivalently,
  \begin{equation}\label{eq:main-qp-cauchy}
    \sup_{a \in \D} \frac{1}{(\mathcal{C}\mu)(a)} \int_{\D} \frac{1}{|1 - \bar a z|} \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty.
  \end{equation}
  Moreover, if $J_\mu$ is bounded, then it is compact if and only if
  \begin{equation}\label{eq:main-qp-comp}
    \lim_{u \to 0} \sup_{a \in \D} \frac{1}{(\mathcal{P}\mu)(a)} \int_{\{1 - |z| \le u\}} \frac{1 - |a|^2}{|1 - \bar a z|^2} \bigl(\mathcal{P}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) = 0,
  \end{equation}
  or equivalently,
  \begin{equation}\label{eq:main-qp-comp-cauchy}
    \lim_{u \to 0} \sup_{a \in \D} \frac{1}{(\mathcal{C}\mu)(a)} \int_{\{1 - |z| \le u\}} \frac{1}{|1 - \bar a z|} \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) = 0.
  \end{equation}

  \item Suppose $0 < q < p$. Then the following three conditions are equivalent:
  \begin{enumerate}
    \item $J_\mu : B_p \to L^q(\mu)$ is bounded;
    \item $J_\mu : B_p \to L^q(\mu)$ is compact;
    \item 
    \begin{equation}\label{eq:main-sub-cauchy}
      \int_{\D} \left( \int_{1 - |z|}^{1} \Bigl( t\, (\mathcal{C}\mu)\bigl((1 - t)e^{i\arg z}\bigr) \Bigr)^{\frac{1}{p-1}} \frac{\dd t}{t} \right)^{\frac{q(p-1)}{p - q}} \dd\mu(z) < \infty.
    \end{equation}
    
  \end{enumerate}
  In particular, when $q = 1$, $J_\mu : B_p \to L^1(\mu)$ is bounded, or equivalently compact, if and only if
  \begin{equation}\label{eq:main-q1}
    \int_{\D} \bigl(\mathcal{P}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty,
  \end{equation}
  or equivalently,
  \begin{equation}\label{eq:main-q1-cauchy}
    \int_{\D} \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty.
  \end{equation}

  \item Suppose $p < q < \infty$. Then $J_\mu : B_p \to L^q(\mu)$ is bounded if and only if
  \begin{equation}\label{eq:main-super-0}
    \sup_{a \in \D} \frac{1}{\bigl(\log \frac{e}{1 - |a|^2}\bigr)^{\frac{q}{p}}} \int_{\D} \left| \log \frac{e}{1 - \bar a z} \right|^q \dd\mu(z) < \infty,
  \end{equation}
  and compact if and only if
  \begin{equation}\label{eq:main-super-comp}
    \lim_{|a| \to 1} \frac{1}{\bigl(\log \frac{e}{1 - |a|^2}\bigr)^{\frac{q}{p}}} \int_{\D} \left| \log \frac{e}{1 - \bar a z} \right|^q \dd\mu(z) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

For the Dirichlet space $B_2 = \mathcal{D}$, Theorem~\ref{thm:main-analytic} says that $J_\mu : \mathcal{D} \to L^1(\mu)$ is bounded and compact if and only if $\mathcal{P}\mu \in L^2(\D, \dd A)$, and $J_\mu : \mathcal{D} \to L^2(\mu)$ is bounded if and only if 
\[
  \sup_{a \in \D} \frac{1}{(\mathcal{P}\mu)(a)} \int_{\D} \frac{1 - |a|^2}{|1 - \bar a z|^2} \bigl(\mathcal{P}\mu(z)\bigr)^2 \dd A(z) < \infty.
\]

Next we consider the Volterra integration operator $T_g$ and the multiplication operator $M_g$ on $B_p$. For $g$ analytic on $\D$, put
\[
  (T_g f)(z) = \int_0^z f(\zeta) g'(\zeta) \dd\zeta,
  \qquad
  (M_g f)(z) = g(z) f(z),
  \qquad z \in \D,
\]
and for $1 < q < \infty$, define the measure
\[
  \dd\mu_{g,q}(z) = |g'(z)|^q (1 - |z|^2)^{q - 2} \dd A(z).
\]
It is well known \cite{GP06, Ste80} that $T_g : B_p \to B_q$ is bounded or compact if and only if $J_{\mu_{g,q}} : B_p \to L^q(\mu_{g,q})$ is, and that $M_g : B_p \to B_p$ is bounded if and only if $g \in H^\infty$ and $T_g : B_p \to B_p$ is bounded. Combining these reductions with Theorem~\ref{thm:main-analytic} yields the following .

\begin{theorem}\label{thm:Tg-Mg}
Let $1 < p < \infty$, $1 < q < \infty$, and let $g$ be analytic on $\D$. Set $\dd\mu_{g,q}(z) = |g'(z)|^q (1 - |z|^2)^{q - 2} \dd A(z)$.
\begin{enumerate}
  \item Consider $T_g : B_p \to B_q$. 
  \begin{enumerate}
    \item Suppose $q = p$. Then $T_g : B_p \to B_p$ is bounded if and only if $g \in B_p$ and
    \[
      \sup_{a \in \D} \frac{1}{(\mathcal{P}\mu_{g,p})(a)}
      \int_{\D} \frac{1 - |a|^2}{|1 - \bar a z|^2}
      \bigl(\mathcal{P}\mu_{g,p}(z)\bigr)^{\frac{p}{p-1}}
      (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty,
    \]
    or equivalently,
    \[
      \sup_{a \in \D} \frac{1}{(\mathcal{C}\mu_{g,p})(a)}
      \int_{\D} \frac{1}{|1 - \bar a z|}
      \bigl(\mathcal{C}\mu_{g,p}(z)\bigr)^{\frac{p}{p-1}}
      (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty.
    \]
    If $T_g$ is bounded, then it is compact if and only if
    \[
      \lim_{u \to 0} \sup_{a \in \D} \frac{1}{(\mathcal{P}\mu_{g,p})(a)}
      \int_{\{1 - |z| \le u\}} \frac{1 - |a|^2}{|1 - \bar a z|^2}
      \bigl(\mathcal{P}\mu_{g,p}(z)\bigr)^{\frac{p}{p-1}}
      (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) = 0,
    \]
    or equivalently,
    \[
      \lim_{u \to 0} \sup_{a \in \D} \frac{1}{(\mathcal{C}\mu_{g,p})(a)}
      \int_{\{1 - |z| \le u\}} \frac{1}{|1 - \bar a z|}
      \bigl(\mathcal{C}\mu_{g,p}(z)\bigr)^{\frac{p}{p-1}}
      (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) = 0.
    \]

    \item Suppose $1 < q < p$. Then $T_g : B_p \to B_q$ is bounded, or equivalently compact, if and only if $g \in B_q$ and
    \[
      \int_{\D} \left( \int_{1 - |z|}^{1}
      \Bigl( t\, (\mathcal{C}\mu_{g,q})\bigl((1 - t)e^{i\arg z}\bigr) \Bigr)^{\frac{1}{p-1}}
      \frac{\dd t}{t} \right)^{\frac{q(p-1)}{p - q}}
      |g'(z)|^q (1 - |z|^2)^{q - 2} \dd A(z) < \infty.
    \]

    \item Suppose $p < q < \infty$. Then $T_g : B_p \to B_q$ is bounded if and only if
    \[
      \sup_{a \in \D} \frac{1}{\bigl(\log \frac{e}{1 - |a|^2}\bigr)^{\frac{q}{p}}}
      \int_{\D} \left| \log \frac{e}{1 - \bar a z} \right|^q
      |g'(z)|^q (1 - |z|^2)^{q - 2} \dd A(z) < \infty,
    \]
    and compact if and only if
    \[
      \lim_{|a| \to 1} \frac{1}{\bigl(\log \frac{e}{1 - |a|^2}\bigr)^{\frac{q}{p}}}
      \int_{\D} \left| \log \frac{e}{1 - \bar a z} \right|^q
      |g'(z)|^q (1 - |z|^2)^{q - 2} \dd A(z) = 0.
    \]
  \end{enumerate}

  \item  
  $M_g : B_p \to B_p$ is bounded if and only if $g \in H^\infty \cap B_p$ and
  \[
    \sup_{a \in \D} \frac{1}{(\mathcal{P}\mu_{g,p})(a)}
    \int_{\D} \frac{1 - |a|^2}{|1 - \bar a z|^2}
    \bigl(\mathcal{P}\mu_{g,p}(z)\bigr)^{\frac{p}{p-1}}
    (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty,
  \]
  or equivalently,
  \[
    \sup_{a \in \D} \frac{1}{(\mathcal{C}\mu_{g,p})(a)}
    \int_{\D} \frac{1}{|1 - \bar a z|}
    \bigl(\mathcal{C}\mu_{g,p}(z)\bigr)^{\frac{p}{p-1}}
    (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty.
  \]
  Equivalently, $M_g$ is bounded if and only if $g \in H^\infty \cap B_p$ and $\mu_{g,p}$ satisfies the narrow-box condition in Lemma~\ref{lem:box-diag} with $q = p$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:recover}
Theorem~\ref{thm:main-analytic} and the narrow-box in Sections~3 and 4 recover the known characterizations of $q$-Carleson measures for $B_p$ directly on $\D$. For $p = q = 2$, \eqref{eq:main-qp-sweep}--\eqref{eq:main-qp-cauchy} and \eqref{eq:box-diag} replace the logarithmic capacity condition of \cite{Ste80}. For $1 < p \le q < \infty$, condition \eqref{eq:box-diag} recovers the results of \cite{ARS02, ARS06} without Bergman trees or box intersections, and when $q = p$ the potential tests \eqref{eq:main-qp-sweep}--\eqref{eq:main-qp-cauchy} also agree with the positive-kernel trace framework of \cite{KV99}. When $p < q < \infty$, Lemma~\ref{lem:box-super} and \eqref{eq:super-lower} reduce \eqref{eq:box-diag} directly to the Carleson condition $\sup_{I \subset \T}\mu(S(I))(\log(e/|I|))^{q(p-1)/p} < \infty$ of \cite{ARS02, GP06}. For $0 < q < p$, condition \eqref{eq:box-sub} gives a narrow-box version of Arcozzi's Wolff-potential condition \cite{Arc05} for $1 < q < p$ and extends directly to $0 < q \le 1$, matching \cite{COV06}.
\end{remark}

The rest of the paper is arranged as follows. Section~2 reduces $J_\mu$ to positive operators $T$ and $T_2$ and states a compactness criterion. Section~3 treats $0 < q < p$ via the radial potential $V$. Section~4 develops the weighted comparison, covering estimate, and narrow-box criteria for $p \le q < \infty$. Section~5 proves Theorems~\ref{thm:main-analytic} and \ref{thm:Tg-Mg} and gives a radial example for $q \ge p$.

Throughout this paper, $A \lesssim B$ means $A \le CB$ for some constant $C>0$, and $A \asymp B$ means $A \lesssim B \lesssim A$.
\section{Preliminaries}

Throughout the rest of the paper, we fix $1 < p < \infty$ and $0 < q < \infty$.Observe that
\[
  1 - |z| \le 1 - |z|^2 = (1 - |z|)(1 + |z|) \le 2(1 - |z|)
\]
for all $z \in \D$. For nonzero $a, z \in \D$, a direct calculation gives
\begin{align*}
  |1 - \bar a z|^2
  &= 1 - 2|a||z|\cos(\arg z - \arg a) + |a|^2|z|^2 \\
  &= (1 - |a||z|)^2 + 4|a||z| \sin^2\!\left(\frac{\arg z - \arg a}{2}\right).
\end{align*}
Since 
\begin{equation*}
\frac{2}{\pi} d(\arg a, \arg z) \le 2\bigl|\sin\frac{\arg z - \arg a}{2}\bigr| \le d(\arg a, \arg z)
\end{equation*}
and
\begin{equation*}
1 - |a||z| \asymp (1 - |a|) + (1 - |z|),
\end{equation*}
it follows that
\begin{equation}\label{eq:D-equiv}
  |1 - \bar a z| \asymp (1 - |a|) + (1 - |z|) + d(\arg a, \arg z)
\end{equation}
whenever $|a|,|z|\geq 1/2$. Consequently, \eqref{eq:D-equiv} holds for all $a,z\in\D$.

On this region $\{a \in \D : 1 - |a| \le 1/4\}$, we use polar coordinates $a = (1 - t)e^{ix}$ with $0 < t \le 1/4$ and $x \in \R/(2\pi\Z)$. Then
\[
  \dd A(a) = \frac{1}{\pi}(1 - t)\dd x\dd t,
\]
and since $\frac{3}{4} \le 1 - t \le 1$, we have $\dd A(a) \asymp \dd x\dd t$ on the region. For any nonnegative measurable function $g$ on $\D$, define two positive integral operators by
\begin{align*}
  (Tg)(z) &= \int_{\D} \mathbf{1}_{S_a}(z)\, g(a)\, (1 - |a|^2)^{-2} \dd A(a), \\
  (T_2 g)(z) &= \int_{\D} \left(\frac{1 - |a|^2}{|1 - \bar a z|}\right)^2 g(a)\, (1 - |a|^2)^{-2} \dd A(a).
\end{align*}
For $1 - |z| \le 1/4$, the condition $z \in S_a$ with $a$ in the region means that $1 - |a| \ge 1 - |z|$ and $d(\arg z, \arg a) \le \frac{\pi}{16}(1 - |a|)$. For $1 - |a| > 1/4$, we have $S_a = \D$. The set $\{(a, z) : z \in S_a\}$ is Borel in $\D \times \D$. For an arc $I \subset \T$ with center $e^{ix}$ and $|I| \le 1/4$, the condition $S_z \subseteq S(I)$ is equivalent to $t = 1 - |z| \le |I|$ and $d(\arg z, x) \le \frac{\pi}{16}(|I| - t)$. Hence all the functions and integration regions used below are measurable.

The first lemma constructs a analytic function in $B_p$ whose real part dominates both $T_2 g$ and $Tg$.

\begin{lemma}\label{lem:hol-majorant}
Let $1<p<\infty$ and let $g$ be a nonnegative measurable function on $\D$ satisfying
\[
  \int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a) < \infty.
\]
Then the analytic function
\begin{equation}\label{eq:Fg-def}
  (Fg)(z) = \int_{\D} \frac{g(a)}{1 - \bar a z} (1 - |a|^2)^{-1} \dd A(a), \qquad z \in \D,
\end{equation}
belongs to $B_p$ and satisfies
\begin{equation}\label{eq:Fg-bound}
  \|Fg\|_{B_p}^p \lesssim \int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a).
\end{equation}
Moreover,
\begin{equation}\label{eq:Fg-real}
  \operatorname{Re}(Fg)(z) \ge \frac{1}{2}(T_2 g)(z) \gtrsim (Tg)(z) \qquad (z \in \D).
\end{equation}
\end{lemma}

\begin{proof}
To establish the locally uniform convergence of \eqref{eq:Fg-def}, observe that 
\[
  \frac{p}{p-1}\left(-1 + \frac{2}{p}\right)
  = \frac{2 - p}{p - 1}
  = -1 + \frac{1}{p - 1} > -1.
\]
By H\"older's inequality, we obtain
\begin{align*}
  \int_{\D} g(a) (1 - |a|^2)^{-1} \dd A(a)
  &\le \left(\int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a)\right)^{\frac{1}{p}} \\
  &\quad \times \left(\int_{\D} (1 - |a|^2)^{\frac{2 - p}{p - 1}} \dd A(a)\right)^{\frac{p-1}{p}}\\
  &\quad\lesssim
    \left(
      \int_{\D}g(a)^p(1-|a|^2)^{-2}\dd A(a)
    \right)^{\frac{1}{p}}.
\end{align*}
For any $0< r < 1$, and when $|z|\le r$, we have $|1 - \bar a z| \ge 1 - r$. Thus
\[
  \left|\frac{g(a)}{1 - \bar a z}(1 - |a|^2)^{-1}\right|
  \le \frac{g(a)(1 - |a|^2)^{-1}}{1 - r},
  \qquad a \in \D,\; |z| \le r.
\]
Hence \eqref{eq:Fg-def} converges uniformly on $\{|z| \le r\}$ and defines an analytic function on $\D$. Taking $z = 0$ gives
\[
  |(Fg)(0)|^p
  \le \left(\int_{\D} g(a)(1 - |a|^2)^{-1} \dd A(a)\right)^p
  \lesssim \int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a).
\]

Next, we prove \eqref{eq:Fg-real}. For any $a, z \in \D$, we have
\begin{equation*}
  \operatorname{Re}\frac{1}{1 - \bar a z}
  = \frac{1 - \operatorname{Re}(\bar a z)}{|1 - \bar a z|^2}
   \ge \frac{1 - |a||z|}{|1 - \bar a z|^2} 
  \ge \frac{1 - |a|}{|1 - \bar a z|^2}
   \ge \frac{1 - |a|^2}{2 |1 - \bar a z|^2}.
\end{equation*}
Thus
\begin{align*}
  \operatorname{Re}(Fg)(z)
  &\ge \frac{1}{2} \int_{\D} \frac{1 - |a|^2}{|1 - \bar a z|^2}\, g(a)\, (1 - |a|^2)^{-1} \dd A(a) \\
  &= \frac{1}{2} \int_{\D} \left(\frac{1 - |a|^2}{|1 - \bar a z|}\right)^2 g(a)\, (1 - |a|^2)^{-2} \dd A(a)\\
  &= \frac{1}{2}(T_2 g)(z).
\end{align*}
For $z \in S_a$ with $1 - |a| \le 1/4$, we have $1 - |z| \le 1 - |a|$ and $d(\arg z, \arg a) \le \frac{\pi}{16}(1 - |a|)$. By \eqref{eq:D-equiv},
\[
  |1 - \bar a z| \lesssim (1 - |a|) + (1 - |z|) + d(\arg z, \arg a) \lesssim 1 - |a|^2.
\]
For $1 - |a| > 1/4$, we also have $|1 - \bar a z| \le 2 \lesssim 1 - |a|^2$. Thus
\[
  \left(\frac{1 - |a|^2}{|1 - \bar a z|}\right)^2 \gtrsim \mathbf{1}_{S_a}(z),
\]
which gives $(T_2 g)(z) \gtrsim (Tg)(z)$ and proves \eqref{eq:Fg-real}.

To estimate  \eqref{eq:Fg-bound}, differentiating \eqref{eq:Fg-def}  yields
\[
  (Fg)'(z) = \int_{\D} \frac{\bar a\, g(a)}{(1 - \bar a z)^2} (1 - |a|^2)^{-1} \dd A(a),
\]
which gives
\[
  |(Fg)'(z)| \le \int_{\D} \frac{g(a)(1 - |a|^2)^{-1}}{|1 - \bar a z|^2} \dd A(a).
\]
Setting $\gamma = p - 2$ and $h(a) = g(a)(1 - |a|^2)^{-1}$, we have $p(-1) + \gamma = -p + p - 2 = -2$, and hence
\[
  \int_{\D} h(a)^p (1 - |a|^2)^\gamma \dd A(a)
  = \int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a).
\]
By Forelli--Rudin estimate \cite[Theorem 1.7]{Zhu07}, for any $-1 < v < 0$ and any $z \in \D$, we have
\begin{equation}\label{eq:FR-basic}
  \int_{\D} \frac{(1 - |a|^2)^v}{|1 - \bar a z|^2} \dd A(a) \lesssim (1 - |z|^2)^v.
\end{equation}

Since $1 < p < \infty$, we have $-1 < \gamma < p - 1$, which gives $\frac{\gamma}{p} < \frac{p - 1}{p}$ and $0 < \frac{p - 1}{p}$. We may therefore choose a real number $\ell$ satisfying
\[
  \max\left\{0,\, \frac{\gamma}{p}\right\} < \ell < \frac{p - 1}{p}.
\]
This choice ensures that $-1<-\frac{\ell p}{p-1}<0$ and $-1<\gamma-\ell p<0$.
By H\"older's inequality and \eqref{eq:FR-basic} with $v = -\frac{\ell p}{p-1}$, we obtain
\begin{align*}
  |(Fg)'(z)|^p
  &\le \left(\int_{\D} \frac{h(a)^p (1 - |a|^2)^{\ell p}}{|1 - \bar a z|^2} \dd A(a)\right)
       \left(\int_{\D} \frac{(1 - |a|^2)^{-\frac{\ell p}{p-1}}}{|1 - \bar a z|^2} \dd A(a)\right)^{p-1} \\
  &\lesssim (1 - |z|^2)^{-\ell p} \int_{\D} \frac{h(a)^p (1 - |a|^2)^{\ell p}}{|1 - \bar a z|^2} \dd A(a).
\end{align*}
By Fubini's theorem and \eqref{eq:FR-basic},
\begin{align*}
  \int_{\D} |(Fg)'(z)|^p (1 - |z|^2)^\gamma \dd A(z)
  &\lesssim \int_{\D} h(a)^p (1 - |a|^2)^{\ell p} \left(\int_{\D} \frac{(1 - |z|^2)^{\gamma - \ell p}}{|1 - \bar a z|^2} \dd A(z)\right) \dd A(a) \\
  &\lesssim \int_{\D} h(a)^p (1 - |a|^2)^{\ell p} (1 - |a|^2)^{\gamma - \ell p} \dd A(a) \\
  &= \int_{\D} h(a)^p (1 - |a|^2)^\gamma \dd A(a) \\
  &= \int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a).
\end{align*}
Combining this with the estimate for $|(Fg)(0)|^p$ proves \eqref{eq:Fg-bound}.
\end{proof}

Next we bound each $f \in B_p$ by $Tg_f$ to study $J_\mu$ via $T$ and $T_2$.

\begin{lemma}\label{lem:domination}
Let $1<p<\infty$ and $0<q<\infty$. For every $f \in B_p$, there exists a nonnegative measurable function $g_f$ on $\D$ satisfying $|f(z)| \le (Tg_f)(z)$ for all $z \in \D$ and
\begin{equation}\label{eq:gf-norm}
  \int_{\D} g_f(a)^p (1 - |a|^2)^{-2} \dd A(a) \lesssim \|f\|_{B_p}^p.
\end{equation}
Consequently, for any finite positive Borel measure $\mu$ on $\D$, the inclusion $J_\mu : B_p \to L^q(\mu)$ is bounded if and only if there exists a constant $C > 0$ such that
\begin{equation}\label{eq:T-bdd}
  \left(\int_{\D} (Tg)(z)^q \dd\mu(z)\right)^{1/q}
  \le C \left(\int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a)\right)^{1/p}
\end{equation}
for every nonnegative measurable function $g$ on $\D$. Equivalently, \eqref{eq:T-bdd} holds with $T_2 g$ in place of $Tg$.
\end{lemma}

\begin{proof}
Fix $f \in B_p$. For $a = (1 - t)e^{ix} $ with $0<t\leq 1/4$, define
\[
  g_f(a) = C_0\, t \sup_{d(x, y) \le \frac{\pi t}{16}} |f'((1 - t)e^{iy})|,
\]
where $C_0 > 0$ is a sufficiently large constant. For $a\in\D$ with $1-|a|>1/4$, set $g_f(a)=C_0\|f\|_{B_p}$.

For any $w \in \D$ with $|w| \le 3/4$, the disc $\{\xi \in \D : |\xi - w| < 1/8\}$ is contained in $\{|\xi| < 7/8\}$. In particular, $1 - |\xi|^2 \asymp 1$ on this disc. By subharmonicity of $|f'|^p$,
\begin{align*}
  |f'(w)|^p
  &\le 64 \int_{|\xi - w| < 1/8} |f'(\xi)|^p \dd A(\xi) \\
  &\lesssim \int_{\D} |f'(\xi)|^p (1 - |\xi|^2)^{p - 2} \dd A(\xi)\\
  &\le \|f\|_{B_p}^p.
\end{align*}
Therefore $\sup_{|w| \le 3/4} |f'(w)| \lesssim \|f\|_{B_p}$.Thus
\[
  |f(z)| \le |f(0)| + \int_0^{|z|} |f'(r e^{i\arg z})| \dd r \lesssim \|f\|_{B_p}.
\]
for every $|z| \le 3/4$. Since $S_a = \D$ whenever $1 - |a| > 1/4$, then
\[
  \int_{\{1 - |a| > 1/4\}} C_0 \|f\|_{B_p}\, (1 - |a|^2)^{-2} \dd A(a)
  = c_1 C_0 \|f\|_{B_p}.
\]
By the estimate above, there is a constant $C_1 > 0$ such that $|f(w)| \le C_1 \|f\|_{B_p}$ for all $|w| \le 3/4$. Choosing $C_0 \ge C_1 / c_1$, we get
\[
  |f(z)| \le C_1 \|f\|_{B_p} \le c_1 C_0 \|f\|_{B_p} \le (Tg_f)(z),
  \qquad |z| \le \frac{3}{4}.
\]
For $|z| > 3/4$, the point $\frac{3}{4}e^{i\arg z}$ has modulus $3/4$, so
\[
  \left|f\!\left(\frac{3}{4}e^{i\arg z}\right)\right|
  \le C_1 \|f\|_{B_p}
  \le c_1 C_0 \|f\|_{B_p}
  = \int_{\{1 - |a| > 1/4\}} g_f(a)\, (1 - |a|^2)^{-2} \dd A(a).
\]

Let $z = (1 - s)e^{iy}$ with $0 < s = 1 - |z| \le 1/4$. 
\[
  |f(z)| \le \left|f\!\left(\frac{3}{4}e^{iy}\right)\right| + \int_{s}^{1/4} |f'((1 - t)e^{iy})| \dd t.
\]
Take $a = (1 - t)e^{ix}$ with $t \in [s, 1/4]$ and $d(x, y) \le \frac{\pi t}{16}$. Then
\[
  1 - |z| = s \le t = 1 - |a|,
  \qquad
  d(\arg z, \arg a) = d(y, x) \le \frac{\pi t}{16}.
\]
 Thus $z \in S_a$. By definition of $g_f$,
\[
  g_f(a) \ge C_0\, t |f'((1 - t)e^{iy})|.
\]
Note that
\[
  \int_{d(x, y) \le \frac{\pi t}{16}} \dd x = \frac{\pi t}{8}.
\]
Using the estimate
\[
  (1-|a|^2)^{-2}\dd A(a)
  \geq c_2t^{-2}\dd x\dd t
\]
on the region $0<t\leq 1/4$, 
\begin{align*}
  &\int_{\{a : 1 - |a| \le 1/4,\; z \in S_a\}} g_f(a) (1 - |a|^2)^{-2} \dd A(a) \\
  \ge{}& c_2 C_0 \int_{s}^{1/4} \left(\int_{d(x, y) \le \frac{\pi t}{16}} \dd x\right) t |f'((1 - t)e^{iy})|\, t^{-2} \dd t \\
  ={}& \frac{\pi c_2}{8} C_0 \int_{s}^{1/4} |f'((1 - t)e^{iy})| \dd t.
\end{align*}

Taking $C_0$ sufficiently large satisfying $C_0\geq\frac{8}{\pi c_2}$ and combining this estimate  give $|f(z)| \le (Tg_f)(z)$ for every $z \in \D$.

To prove \eqref{eq:gf-norm}, observe that the region $\{1 - |a| > 1/4\}$ we have
\[
  \int_{\{1 - |a| > 1/4\}} g_f(a)^p (1 - |a|^2)^{-2} \dd A(a)
  \lesssim \|f\|_{B_p}^p.
\]
On the region, take $a = (1 - t)e^{ix}$ with $0 < t \le 1/4$, and any $w = (1 - t)e^{iy}$ with $d(x, y) \le \frac{\pi t}{16}$. Then
\[
  |w - a| = (1 - t) \cdot 2\left|\sin\frac{y - x}{2}\right| \le d(x, y) \le \frac{\pi t}{16} < \frac{t}{4}.
\]
Hence the disc $\{\xi \in \D : |\xi - w| < t/4\}$ is contained in $\{\xi \in \D : |\xi - a| < t/2\}$. By subharmonicity of $|f'|^p$,
\[
  |f'(w)|^p \le \frac{16}{t^2} \int_{|\xi - w| < t/4} |f'(\xi)|^p \dd A(\xi)
  \le \frac{16}{t^2} \int_{|\xi - a| < t/2} |f'(\xi)|^p \dd A(\xi).
\]
Hence
\[
  g_f(a)^p \lesssim t^{p - 2} \int_{|\xi - a| < t/2} |f'(\xi)|^p \dd A(\xi).
\]
Notice that when $|\xi - a| < t/2$, we have $\frac{1}{2}t \le 1 - |\xi| \le \frac{3}{2}t$, and hence $t \asymp 1 - |\xi|$ and $|a - \xi| < 1 - |\xi|$. For each fixed $\xi \in \D$, the set $\{a : 1 - |a| \le 1/4, |\xi - a| < (1 - |a|)/2\}$ is contained in the disc $\{a : |a - \xi| < 1 - |\xi|\}$.By Fubini's theorem,
\begin{align*}
  &\int_{\{1 - |a| \le 1/4\}} g_f(a)^p (1 - |a|^2)^{-2} \dd A(a) \\
  \lesssim{}& \int_{\D} |f'(\xi)|^p \left(\int_{\{|a - \xi| < 1 - |\xi|\}} (1 - |\xi|)^{p - 4} \dd A(a)\right) \dd A(\xi) \\
  \lesssim{}& \int_{\D} |f'(\xi)|^p (1 - |\xi|)^{p - 2} \dd A(\xi)
   \lesssim \|f\|_{B_p}^p.
\end{align*}
This proves \eqref{eq:gf-norm}.

Finally, suppose $J_\mu$ is bounded. For any nonnegative measurable function $g$, Lemma~\ref{lem:hol-majorant} gives $Fg \in B_p$ and $(Tg)(z) \lesssim (T_2 g)(z) \le 2|Fg(z)|$. Thus
\begin{align*}
  \left(\int_{\D} (Tg)(z)^q \dd\mu(z)\right)^{1/q}
  &\lesssim \left(\int_{\D} (T_2 g)(z)^q \dd\mu(z)\right)^{1/q} \\
  &\lesssim \left(\int_{\D} |(Fg)(z)|^q \dd\mu(z)\right)^{1/q} \\
  &\lesssim \|Fg\|_{B_p}
   \lesssim \left(\int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a)\right)^{1/p}.
\end{align*}
Conversely, assume that \eqref{eq:T-bdd} holds. Then for every $f \in B_p$, 
\begin{align*}
  \left(\int_{\D} |f(z)|^q \dd\mu(z)\right)^{1/q}
  &\le \left(\int_{\D} (Tg_f)(z)^q \dd\mu(z)\right)^{1/q} \\
  &\lesssim \left(\int_{\D} g_f(a)^p (1 - |a|^2)^{-2} \dd A(a)\right)^{1/p}\\
  &\lesssim \|f\|_{B_p}.
\end{align*}
Thus $J_\mu$ is bounded. Since $Tg \lesssim T_2 g$, the same holds with $T_2 g$.
\end{proof}

The following compactness criterion is standard, so we omit its proof.

\begin{lemma}\label{lem:tail}
Let $1 < p < \infty$, $0 < q < \infty$, and let $\mu$ be a finite positive Borel measure on $\D$ such that $J_\mu : B_p \to L^q(\mu)$ is bounded. Then $J_\mu$ is compact if and only if
\begin{equation}\label{eq:tail-comp}
  \lim_{u \to 0} \sup_{\|f\|_{B_p} \le 1} \int_{\{1 - |z| \le u\}} |f(z)|^q \dd\mu(z) = 0.
\end{equation}
\end{lemma}

\section{The Case $0 < q < p$}


In this section, we study the range $0 < q < p$. For a nonzero finite positive Borel measure $\mu$ on $\D$, define for $x \in \R/(2\pi\Z)$ and $t > 0$
\[
  V(x, t) = \mu(\D)^{\frac{1}{p-1}} + \int_t^{1/4} \mu\bigl(S(x, u)\bigr)^{\frac{1}{p-1}} \frac{\dd u}{u}.
\]
 For $z \in \D$, set $V(z) = V(\arg z, 1 - |z|)$.

\begin{lemma}\label{lem:V-basic}
Let $1 < p < \infty$, and let $\mu$ be a nonzero finite positive Borel measure on $\D$. For every $L \ge 1$, $V(x, t) \asymp V(y, v)$ whenever $L^{-1} t \le v \le Lt$ and $d(x, y)\le Lt$. Moreover, for every $a_0 > 0$ and $0 < t \le 1/4$,
\begin{equation}\label{eq:V-chain}
  V(x, t)^{a_0} = \mu(\D)^{\frac{a_0}{p-1}} + a_0 \int_t^{1/4} \mu\bigl(S(x, u)\bigr)^{\frac{1}{p-1}} V(x, u)^{a_0 - 1} \frac{\dd u}{u}.
\end{equation}
Furthermore, for every $z \in \D$,
\begin{align}
  V(z) &\asymp \int_{\{a \in \D : z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} (1 - |a|^2)^{-2} \dd A(a) \label{eq:V-area} \\
       &\asymp \mu(\D)^{\frac{1}{p-1}} + \int_{1 - |z|}^{1} \Bigl( t\, (\mathcal{C}\mu)\bigl((1 - t)e^{i\arg z}\bigr) \Bigr)^{\frac{1}{p-1}} \frac{\dd t}{t}. \label{eq:V-cauchy}
\end{align}
\end{lemma}

\begin{proof}
For $t \ge 1/4$,
\[V(x, t) = \mu(\D)^{\frac{1}{p-1}} \le V(y, v).\]
 For $t<1/4$, set $C_1 = \max\{L, 1 + 16L/\pi\}$. For $u \ge t$ and $w \in S(x, u)$, it follows that $1 - |w| \le u \le C_1 u$ and
\[
  d(\arg w, y) \le d(\arg w, x) + d(x, y) \le \frac{\pi u}{16} + Lt \le \frac{\pi u}{16} + Lu \le \frac{\pi}{16}(C_1 u).
\]
Hence $S(x, u) \subseteq S(y, C_1 u)$. Put $s = C_1 u$ yields
\begin{equation*}
  \int_t^{1/4} \mu(S(x, u))^{\frac{1}{p-1}} \frac{\dd u}{u}
  \le \int_t^{1/4} \mu(S(y, C_1 u))^{\frac{1}{p-1}} \frac{\dd u}{u}
  = \int_{C_1 t}^{C_1/4} \mu(S(y, s))^{\frac{1}{p-1}} \frac{\dd s}{s}.
\end{equation*}
Since $C_1 t \ge L t \ge v$,then we obtain
\begin{align*}
  \int_{C_1 t}^{C_1/4} \mu(S(y, s))^{\frac{1}{p-1}} \frac{\dd s}{s}
  &\le \int_{v}^{1/4} \mu(S(y, s))^{\frac{1}{p-1}} \frac{\dd s}{s}
       + \mu(\D)^{\frac{1}{p-1}} \int_{1/4}^{C_1/4} \frac{\dd s}{s} \\
  &\lesssim_L V(y, v).
\end{align*}
Here an integral over $[a, 1/4]$ is taken to be $0$ if $a \ge 1/4$. Adding $\mu(\D)^{\frac{1}{p-1}}$ gives
\[
  V(x, t) \lesssim V(y, v).
\]
Since $L^{-2} v \le t \le L^2 v$ and $d(y, x) \le Lt \le L^2 v$, Changing $(x, t)$ and $(y, v)$ yields $V(y, v) \lesssim V(x, t)$. Thus $V(x, t) \asymp V(y, v)$.

For \eqref{eq:V-chain}, $u \mapsto V(x, u)$ is absolutely continuous on $[t, 1/4]$ with
\[
  V(x, u) \ge \mu(\D)^{\frac{1}{p-1}} > 0.
\]
Hence, for every $a_0 > 0$,
\[
  \frac{\dd}{\dd u}\bigl(V(x, u)^{a_0}\bigr)
  = a_0 V(x, u)^{a_0 - 1} \frac{\dd V(x, u)}{\dd u}
  = -a_0 V(x, u)^{a_0 - 1} \mu\bigl(S(x, u)\bigr)^{\frac{1}{p-1}} \frac{1}{u}
\]
for almost every $u \in [t, 1/4]$.Integrating gives \eqref{eq:V-chain}.

To prove \eqref{eq:V-area}, observe that $S_a = \D$ and $1 - |a|^2 \asymp 1$ on the region $1 - |a| > 1/4$. Consequently
\[
  \int_{\{1 - |a| > 1/4\}} \mu(S_a)^{\frac{1}{p-1}} (1 - |a|^2)^{-2} \dd A(a)
  \asymp \mu(\D)^{\frac{1}{p-1}}.
\]
If $1 - |z| \ge 1/4$, then $z \notin S_a$ for $1 - |a| < 1/4$, so both sides of \eqref{eq:V-area} are comparable to $\mu(\D)^{\frac{1}{p-1}}$.

Now let $z = (1 - r)e^{iy}$ with $0 < r = 1 - |z| < 1/4$. For $a = (1 - t)e^{ix}$ with $0 < t \le 1/4$,
\[
  z \in S_a \iff r \le t \le 1/4 \quad\text{and}\quad d(x, y) \le \frac{\pi t}{16}.
\]
For any such $x$ and any $w \in S(x, t)$, we have $1 - |w| \le t \le 2t$ and
\[
  d(\arg w, y) \le d(\arg w, x) + d(x, y) \le \frac{\pi t}{16} + \frac{\pi t}{16} = \frac{\pi(2t)}{16},
\]
so $S(x, t) \subseteq S(y, 2t)$.
 Then we yields
\begin{align*}
  &\int_{\{1 - |a| \le 1/4,\; z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} (1 - |a|^2)^{-2} \dd A(a)\\
  \lesssim& \int_r^{1/4} \left(\int_{d(x, y) \le \frac{\pi t}{16}} \dd x\right) \mu(S(y, 2t))^{\frac{1}{p-1}} t^{-2} \dd t \\
  \lesssim& \int_{2r}^{1/2} \mu\bigl(S(y, s)\bigr)^{\frac{1}{p-1}} \frac{\dd s}{s}\\
   \lesssim &V(z),
\end{align*}
where the last inequality follows from
\[
  \int_{1/4}^{1/2}
  \mu(S(y,s))^{\frac{1}{p-1}}\frac{\dd s}{s}
  \lesssim \mu(\D)^{\frac{1}{p-1}}.
\]
For the lower bound, whenever $d(x, y) \le \frac{\pi t}{32}$ we have $S(y, t/2) \subseteq S(x, t)$. Then
\begin{align*}
  &\int_{\{1 - |a| \le 1/4, z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} (1 - |a|^2)^{-2} \dd A(a) \\
  \gtrsim& \int_r^{1/4} \left(\int_{d(x, y) \le \frac{\pi t}{32}} \dd x\right) \mu(S(y, t/2))^{\frac{1}{p-1}} t^{-2} \dd t \\
  \gtrsim& \int_{r/2}^{1/8} \mu\bigl(S(y, s)\bigr)^{\frac{1}{p-1}} \frac{\dd s}{s}.
\end{align*}
Since
\[
  \int_{1/8}^{1/4}
  \mu(S(y,s))^{\frac{1}{p-1}}\frac{\dd s}{s}
  \lesssim \mu(\D)^{\frac{1}{p-1}},
\]
hence
\begin{align*}
  \int_{\{a \in \D : z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} (1 - |a|^2)^{-2} \dd A(a)
  &\gtrsim \mu(\D)^{\frac{1}{p-1}} + \int_{r/2}^{1/8} \mu\bigl(S(y, s)\bigr)^{\frac{1}{p-1}} \frac{\dd s}{s} \\
  &\gtrsim \mu(\D)^{\frac{1}{p-1}} + \int_{r}^{1/4} \mu\bigl(S(y, s)\bigr)^{\frac{1}{p-1}} \frac{\dd s}{s}
   = V(z).
\end{align*}
This completes the proof of \eqref{eq:V-area}.

To prove \eqref{eq:V-cauchy}, set $y = \arg z$. For $1/4 < t \le 1$, the estimate $|1 - (1 - t)e^{-iy} w| \ge t > 1/4$ implies that $(\mathcal{C}\mu)((1 - t)e^{iy}) \lesssim \mu(\D)$. Consequently,
\begin{equation*}
  \int_{1/4}^{1}
  \left(t(\mathcal{C}\mu)((1-t)e^{iy})\right)
  ^{\frac{1}{p-1}}
  \frac{\dd t}{t}
  \lesssim \mu(\D)^{\frac{1}{p-1}}.
\end{equation*}
For $0 < t \le 1/4$ and $w \in S(y, t)$, estimate \eqref{eq:D-equiv} gives $|1 - (1 - t)e^{-iy} w| \lesssim t$. Hence
\[
  t\, (\mathcal{C}\mu)((1 - t)e^{iy})
  \ge t \int_{S(y, t)} \frac{\dd\mu(w)}{|1 - (1 - t)e^{-iy} w|}
  \gtrsim \mu(S(y, t)).
\]
Thus
\begin{align*}
  V(z)
  &= \mu(\D)^{\frac{1}{p-1}} + \int_{1 - |z|}^{1/4} \mu\bigl(S(y, t)\bigr)^{\frac{1}{p-1}} \frac{\dd t}{t} \\
  &\lesssim \mu(\D)^{\frac{1}{p-1}} + \int_{1 - |z|}^{1} \Bigl(t\, (\mathcal{C}\mu)\bigl((1 - t)e^{iy}\bigr)\Bigr)^{\frac{1}{p-1}} \frac{\dd t}{t},
\end{align*}
which gives the lower bound in \eqref{eq:V-cauchy}.

For the upper bound in \eqref{eq:V-cauchy}, assume $1 - |z| < 1/4$. Fix $a = (1 - t)e^{iy}$ with $0 < t \le 1/4$ and $w \in \D$. By \eqref{eq:D-equiv}, there is a constant $C_2 \ge 1$ such that
\[
  t + (1 - |w|) + \frac{16}{\pi} d(\arg w, y) \le C_2 |1 - \bar a w|.
\]
In particular, $C_2 |1 - \bar a w| \ge t$, and for every $u \ge C_2 |1 - \bar a w|$ we have $1 - |w| \le u$ and $d(\arg w, y) \le \frac{\pi u}{16}$, so $w \in S(y, u)$.
 It follows that
\[
  \frac{1}{|1 - \bar a w|}
  = C_2 \int_{C_2 |1 - \bar a w|}^\infty \frac{\dd u}{u^2}
  \le C_2 \int_t^\infty \mathbf{1}_{S(y, u)}(w) \frac{\dd u}{u^2}.
\]
Integration  gives
\[
  t(\mathcal{C}\mu)((1 - t)e^{iy})
  \lesssim \int_t^\infty \frac{t}{u} \mu(S(y, u)) \frac{\dd u}{u}.
\]
Set $\varepsilon = 1/2$ and $F(u) = \mu(S(y, u))$. Since $\int_t^\infty (t/u)^{1 - \varepsilon} \frac{\dd u}{u} = (1-\varepsilon)^{-1}$, we obtain
\[
  t\, (\mathcal{C}\mu)((1 - t)e^{iy})
  \lesssim \sup_{u \ge t} \left(\frac{t}{u}\right)^\varepsilon F(u).
\]
For $u \ge t$ and $u\le v \le 2u$, the monotonicity of $v \mapsto \mu(S(y, v))$ gives $F(v) \ge F(u)$ and $(t/v)^\varepsilon \ge 2^{-\varepsilon}(t/u)^\varepsilon$. Hence
\begin{equation*}
  \left(\left(\frac{t}{u}\right)^\varepsilon F(u)\right)^{\frac{1}{p-1}}
  \lesssim \frac{1}{\log 2} \int_u^{2u} \left(\frac{t}{v}\right)^{\frac{\varepsilon}{p-1}} F(v)^{\frac{1}{p-1}} \frac{\dd v}{v} 
  \lesssim \int_t^\infty \left(\frac{t}{v}\right)^{\frac{\varepsilon}{p-1}} F(v)^{\frac{1}{p-1}} \frac{\dd v}{v}.
\end{equation*}
By Fubini's theorem,
\begin{align*}
  \int_{1 - |z|}^{1/4} \bigl(t\, (\mathcal{C}\mu)((1 - t)e^{iy})\bigr)^{\frac{1}{p-1}} \frac{\dd t}{t}
  &\lesssim \int_{1 - |z|}^{1/4} \left(\int_t^\infty \left(\frac{t}{v}\right)^{\frac{\varepsilon}{p-1}} F(v)^{\frac{1}{p-1}} \frac{\dd v}{v}\right) \frac{\dd t}{t} \\
  &= \int_{1 - |z|}^{\infty} F(v)^{\frac{1}{p-1}} \left(\int_{1 - |z|}^{\min(v, 1/4)} \left(\frac{t}{v}\right)^{\frac{\varepsilon}{p-1}} \frac{\dd t}{t}\right) \frac{\dd v}{v}.
\end{align*}
For $v \le 1/4$, the inner integral satisfies
\begin{equation*}
\int_{1-|z|}^{v}
    \left(\frac{t}{v}\right)
    ^{\frac{\varepsilon}{p-1}}\frac{\dd t}{t}
    \leq
    \int_0^v
    \left(\frac{t}{v}\right)
    ^{\frac{\varepsilon}{p-1}}\frac{\dd t}{t}
    =\frac{p-1}{\varepsilon}.
\end{equation*}
Thus the contribution over $1 - |z| \le v \le 1/4$ is bounded by a constant multiple of $V(z)$. For $v > 1/4$ 
\begin{equation*}
\int_{1-|z|}^{1/4}
    \left(\frac{t}{v}\right)
    ^{\frac{\varepsilon}{p-1}}\frac{\dd t}{t}
    \leq
    \int_0^{1/4}
    \left(\frac{t}{v}\right)
    ^{\frac{\varepsilon}{p-1}}\frac{\dd t}{t}
    =\frac{p-1}{\varepsilon}
    (4v)^{-\frac{\varepsilon}{p-1}}.
\end{equation*}
Since $F(v) \le \mu(\D)$, 
\[
  \int_{1/4}^{\infty} F(v)^{\frac{1}{p-1}} (4v)^{-\frac{\varepsilon}{p-1}} \frac{\dd v}{v}
  \lesssim \mu(\D)^{\frac{1}{p-1}} \int_{1/4}^{\infty} v^{-\frac{\varepsilon}{p-1} - 1} \dd v
  \lesssim \mu(\D)^{\frac{1}{p-1}}.
\]
Combining the preceding estimates yields
\[
  \mu(\D)^{\frac{1}{p-1}}
  +
  \int_{1-|z|}^{1}
  \left(t(\mathcal{C}\mu)((1-t)e^{iy})\right)
  ^{\frac{1}{p-1}}\frac{\dd t}{t}
  \lesssim V(z).
\]
This completes the proof of \eqref{eq:V-cauchy}.
\end{proof}

The next lemma gives both the upper bound and the explicit holomorphic test function for $0 < q < p$.

\begin{lemma}\label{lem:sub-witness}
Let $1 < p < \infty$, and let $\mu$ be a nonzero finite positive Borel measure on $\D$. Then, for every $f \in B_p$,
\begin{equation}\label{eq:V-upper}
  \int_{\D} \frac{|f(z)|^p}{V(z)^{p - 1}} \dd\mu(z) \lesssim \|f\|_{B_p}^p.
\end{equation}
Moreover, let $s > 0$ and suppose that $\int_{\D} V(z)^s \dd\mu(z) < \infty$. Setting $\lambda = (s - 1)/p$ and $g(a) = \mu(S_a)^{\frac{1}{p-1}} V(a)^\lambda$. Then the analytic function $Fg$ defined in \eqref{eq:Fg-def} satisfies
\begin{equation}\label{eq:V-lower}
  \|Fg\|_{B_p}^p \lesssim \int_{\D} V(z)^s \dd\mu(z)
  \qquad\text{and}\qquad
  \operatorname{Re}(Fg)(z) \gtrsim V(z)^{1 + \lambda} \quad (z \in \D).
\end{equation}
\end{lemma}

\begin{proof}
To prove \eqref{eq:V-upper}, observe that by Fubini's theorem,
\begin{equation*}
  \int_{\D} \left(\int_{\{a : z \in S_a,\; \mu(S_a) = 0\}} (1 - |a|^2)^{-2} \dd A(a)\right) \dd\mu(z)= \int_{\{\mu(S_a) = 0\}} \mu(S_a) (1 - |a|^2)^{-2} \dd A(a)= 0.
\end{equation*}
Consequently,
\[
  \int_{\{a:z\in S_a,\,\mu(S_a)=0\}}
  (1-|a|^2)^{-2}\dd A(a)=0
\]
for $\mu$-almost every $z\in\D$. Thus the integration in $(Tg)(z)$ may be restricted
to the region $\mu(S_a)>0$. For any nonnegative measurable function $g$, H\"older's inequality together with \eqref{eq:V-area} yields 
\begin{align*}
  (Tg)(z)^p
  &= \left(\int_{\{a : z \in S_a,\; \mu(S_a) > 0\}} \frac{g(a)}{\mu(S_a)^{1/p}} \cdot \mu(S_a)^{1/p}\, (1 - |a|^2)^{-2} \dd A(a)\right)^p \\
  &\le \left(\int_{\{a : z \in S_a,\; \mu(S_a) > 0\}} \frac{g(a)^p}{\mu(S_a)} (1 - |a|^2)^{-2} \dd A(a)\right) \\
  &\quad \times \left(\int_{\{a : z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} (1 - |a|^2)^{-2} \dd A(a)\right)^{p - 1} \\
  &\lesssim V(z)^{p - 1} \int_{\{a : z \in S_a,\; \mu(S_a) > 0\}} \frac{g(a)^p}{\mu(S_a)} (1 - |a|^2)^{-2} \dd A(a)
\end{align*}
for $\mu$-almost every $z$. By Fubini's theorem,
\begin{align*}
  \int_{\D} \frac{(Tg)(z)^p}{V(z)^{p - 1}} \dd\mu(z)
  &\lesssim \int_{\{\mu(S_a) > 0\}} \frac{g(a)^p}{\mu(S_a)} \left(\int_{S_a} \dd\mu(z)\right) (1 - |a|^2)^{-2} \dd A(a) \\
  &= \int_{\{\mu(S_a) > 0\}} g(a)^p (1 - |a|^2)^{-2} \dd A(a)\\
  &\le\int_{\D}g(a)^p(1-|a|^2)^{-2}\dd A(a).
\end{align*}
Taking $g = g_f$ from Lemma~\ref{lem:domination} yields
\begin{equation*}
\int_{\D}\frac{|f(z)|^p}{V(z)^{p-1}}\dd\mu(z)\le\int_{\D}\frac{(Tg_f)(z)^p}{V(z)^{p-1}}\dd\mu(z)
\lesssim\int_{\D}g_f(a)^p(1-|a|^2)^{-2}\dd A(a)\lesssim \|f\|_{B_p}^p,
\end{equation*}
which proves \eqref{eq:V-upper}.

Suppose that $\int_{\D} V(z)^s \dd\mu(z) < \infty$ and set $g(a) = \mu(S_a)^{\frac{1}{p-1}} V(a)^\lambda$ with $\lambda = (s - 1)/p$. Since $\frac{p}{p-1} = 1 + \frac{1}{p-1}$ and $p\lambda = s - 1$, Fubini's theorem yields
\begin{align*}
  \int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a)
  &= \int_{\D} \mu(S_a)^{\frac{p}{p-1}} V(a)^{s - 1} (1 - |a|^2)^{-2} \dd A(a) \\
  &= \int_{\D} \left(\int_{\{a : z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} V(a)^{s - 1} (1 - |a|^2)^{-2} \dd A(a)\right) \dd\mu(z).
\end{align*}
Fix $z = (1 - r)e^{iy} \in \D$ with $r = 1 - |z|$, assigning $y=0$ at the origin.For $r \ge 1/4$, the set $\{a : 1 - |a| \le 1/4,\; z \in S_a\}$ has area zero, so
\[
  \int_{\{a : 1 - |a| \le 1/4,\; z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} V(a)^{s - 1} (1 - |a|^2)^{-2} \dd A(a) = 0.
\]
On the region $1 - |a| > 1/4$, the identities $S_a = \D$ and $V(a) = \mu(\D)^{\frac{1}{p-1}}$ give
\begin{equation*}
  \int_{\{1 - |a| > 1/4\}} \mu(S_a)^{\frac{1}{p-1}} V(a)^{s - 1} (1 - |a|^2)^{-2} \dd A(a)
  \asymp \mu(\D)^{\frac{s}{p-1}} \le V(z)^s.
\end{equation*}
For $0<r<1/4$, the condition $z \in S_a$ with $a = (1 - t)e^{ix}$ and $0<t\le 1/4$ implies that $r \le t \le 1/4$ and $d(x, y) \le \frac{\pi t}{16}$. Hence $\mu(S(x, t)) \le \mu(S(y, 2t))$ and $V(x, t) \asymp V(y, 2t)$ by Lemma~\ref{lem:V-basic}. By \eqref{eq:V-chain} with $a_0 = s$,
\begin{align*}
  &\int_{\{a : 1 - |a| \le 1/4,\; z \in S_a\}} \mu(S_a)^{\frac{1}{p-1}} V(a)^{s - 1} (1 - |a|^2)^{-2} \dd A(a)\\
  \lesssim& \int_{r}^{1/4} \mu\bigl(S(y, 2t)\bigr)^{\frac{1}{p-1}} V(y, 2t)^{s - 1} \frac{\dd t}{t} \\
  \lesssim& \int_{2r}^{1/2} \mu\bigl(S(y, u)\bigr)^{\frac{1}{p-1}} V(y, u)^{s - 1} \frac{\dd u}{u} \\
  \lesssim& V(z)^s,
\end{align*}
since
\[
  \int_{1/4}^{1/2} \mu\bigl(S(y, u)\bigr)^{\frac{1}{p-1}} V(y, u)^{s-1} \frac{\dd u}{u}
  = \mu(\D)^{\frac{s}{p-1}} \int_{1/4}^{1/2} \frac{\dd u}{u}
  = (\log 2)\, \mu(\D)^{\frac{s}{p-1}}
  \le V(z)^s.
\]
Combining the preceding estimates gives
\[
  \int_{\D}
  g(a)^p(1-|a|^2)^{-2}\dd A(a)
  \lesssim
  \int_{\D}V(z)^s\dd\mu(z).
\]
By \eqref{eq:Fg-bound},
\[
  \|Fg\|_{B_p}^p
  \lesssim \int_{\D} g(a)^p (1 - |a|^2)^{-2} \dd A(a)
  \lesssim \int_{\D} V(z)^s \dd\mu(z).
\]
Next, by \eqref{eq:Fg-real}, $\operatorname{Re}(Fg)(z) \gtrsim (Tg)(z)$.
 On the region $1 - |a| > 1/4$, we have
\begin{equation*}
  \int_{\{1 - |a| > 1/4\}} g(a) (1 - |a|^2)^{-2} \dd A(a)
  \asymp \mu(\D)^{\frac{1 + \lambda}{p-1}}.
\end{equation*}
For $0<r<1/4    $, restricting to $d(x, y) \le \frac{\pi t}{32}$ gives $S(y, t/2) \subseteq S(x, t)$ and $V(x, t) \asymp V(y, t/2)$ by Lemma~\ref{lem:V-basic}. By \eqref{eq:V-chain} with $a_0 = 1 + \lambda$,
\begin{align*}
  (Tg)(z)
  &\gtrsim \mu(\D)^{\frac{1 + \lambda}{p-1}}
           + \int_{r}^{1/4} \left(\int_{d(x, y) \le \frac{\pi t}{32}} \dd x\right) \mu(S(y, t/2))^{\frac{1}{p-1}} V(y, t/2)^\lambda t^{-2} \dd t \\
  &\gtrsim \mu(\D)^{\frac{1 + \lambda}{p-1}}
           + \int_{r/2}^{1/8} \mu\bigl(S(y, u)\bigr)^{\frac{1}{p-1}} V(y, u)^\lambda \frac{\dd u}{u} \\
  &\gtrsim V(z)^{1 + \lambda},
\end{align*}
where the last inequality follows from \eqref{eq:V-chain} and the estimate
\[
  \int_{1/8}^{1/4}
  \mu(S(y,u))^{\frac{1}{p-1}}
  V(y,u)^\lambda\frac{\dd u}{u}
  \lesssim
  \mu(\D)^{\frac{1+\lambda}{p-1}}.
\]
For $r \ge 1/4$, we have $V(z) = \mu(\D)^{\frac{1}{p-1}}$ and
\[
  (Tg)(z)
  \ge \int_{\{1 - |a| > 1/4\}} g(a) (1 - |a|^2)^{-2} \dd A(a)
  \asymp \mu(\D)^{\frac{1 + \lambda}{p-1}}
  = V(z)^{1 + \lambda}.
\]
 Consequently,
\[
  \operatorname{Re}(Fg)(z)
  \gtrsim V(z)^{1+\lambda},
  \qquad z\in\D.
\]
This completes the proof of \eqref{eq:V-lower}.
\end{proof}

\begin{lemma}\label{lem:box-sub}
Let $1 < p < \infty$, $0 < q < p$, and let $\mu$ be a finite positive Borel measure on $\D$. Then $J_\mu : B_p \to L^q(\mu)$ is bounded, or equivalently compact, if and only if
\begin{equation}\label{eq:box-sub}
  \int_{\D} \left( \int_{1 - |z|}^{1/4} \mu\bigl(S(\arg z, t)\bigr)^{\frac{1}{p-1}} \frac{\dd t}{t} \right)^{\frac{q(p-1)}{p - q}} \dd\mu(z) < \infty,
\end{equation}
with the inner integral taken to be $0$ for $1 - |z| \ge 1/4$. For $q = 1$, this is equivalent to
\begin{equation}\label{eq:box-q1}
  \int_{\{1 - |z| \le 1/4\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) < \infty.
\end{equation}
\end{lemma}

\begin{proof}
The case $\mu \equiv 0$ is trivial, so assume $\mu(\D) > 0$. Set
\[
  s = \frac{q(p - 1)}{p - q} > 0.
\]
Then \eqref{eq:box-sub} holds if and only if $\int_{\D} V(z)^s \dd\mu(z) < \infty$.

Assume first that $\int_{\D} V(z)^s \dd\mu(z) < \infty$. Fix $f \in B_p$. By H\"older's inequality and \eqref{eq:V-upper},
\begin{align*}
  \int_{\D} |f(z)|^q \dd\mu(z)
  &= \int_{\D} \frac{|f(z)|^q}{V(z)^{\frac{q(p-1)}{p}}} \cdot V(z)^{\frac{q(p-1)}{p}} \dd\mu(z) \\
  &\le \left(\int_{\D} \frac{|f(z)|^p}{V(z)^{p-1}} \dd\mu(z)\right)^{\frac{q}{p}}
       \left(\int_{\D} V(z)^{\frac{q(p-1)}{p-q}} \dd\mu(z)\right)^{\frac{p-q}{p}} \\
  &\lesssim \|f\|_{B_p}^q \left(\int_{\D} V(z)^s \dd\mu(z)\right)^{\frac{p-q}{p}}.
\end{align*}
Thus $J_\mu : B_p \to L^q(\mu)$ is bounded. Similarly, for $0 < u \le 1$,
\begin{align*}
  \int_{\{1 - |z| \le u\}} |f(z)|^q \dd\mu(z)
  &\le \left(\int_{\D} \frac{|f(z)|^p}{V(z)^{p-1}} \dd\mu(z)\right)^{\frac{q}{p}}
       \left(\int_{\{1 - |z| \le u\}} V(z)^s \dd\mu(z)\right)^{\frac{p-q}{p}} \\
  &\lesssim \|f\|_{B_p}^q \left(\int_{\{1 - |z| \le u\}} V(z)^s \dd\mu(z)\right)^{\frac{p-q}{p}}.
\end{align*}
By dominated convergence and Lemma~\ref{lem:tail}, $J_\mu$ is compact.

Conversely, suppose $J_\mu : B_p \to L^q(\mu)$ is bounded, so there is $C > 0$ such that $\int_{\D} |f|^q \dd\mu \le C^q \|f\|_{B_p}^q$ for all $f \in B_p$. For $3/4 < R < 1$, let $\mu^{(R)} = \mathbf{1}_{\{|z| \le R\}}\mu$. Since $\mu(\D) > 0$, we have $\mu^{(R)}(\D) > 0$ for all $R$ close to $1$. Let $V_R$ be the radial potential of $\mu^{(R)}$. For $|z| \le R$, we have $1 - |z| \ge 1 - R > 0$, so
\[
  V_R(z) \le \mu(\D)^{\frac{1}{p-1}} \left(1 + \int_{1 - R}^{1/4} \frac{\dd t}{t}\right) < \infty,
\]
and hence $\int_{\D} V_R(z)^s \dd\mu^{(R)}(z) < \infty$. Set $\lambda = (s - 1)/p$. Direct algebra gives
\[
  q(1 + \lambda)
  = q \cdot \frac{p + s - 1}{p}
  = \frac{q}{p} \cdot \frac{p(p - q) + q(p - 1) - (p - q)}{p - q}
  = \frac{q(p - 1)}{p - q} = s.
\]
By Lemma~\ref{lem:sub-witness} applied to $\mu^{(R)}$, there is a analytic function $F_R \in B_p$ such that
\[
  \|F_R\|_{B_p}^p \lesssim \int_{|z| \le R} V_R(z)^s \dd\mu(z)
  \qquad\text{and}\qquad
  |F_R(z)| \ge \operatorname{Re} F_R(z) \gtrsim V_R(z)^{1 + \lambda}
\]
for all $z \in \D$. Therefore
\begin{align*}
  \int_{|z| \le R} V_R(z)^s \dd\mu(z)
  &= \int_{|z| \le R} V_R(z)^{q(1 + \lambda)} \dd\mu(z) \\
  &\lesssim \int_{\D} |F_R(z)|^q \dd\mu(z) \\
  &\le C^q \|F_R\|_{B_p}^q
   \lesssim C^q \left(\int_{|z| \le R} V_R(z)^s \dd\mu(z)\right)^{\frac{q}{p}}.
\end{align*}
Hence
\[
  \left(\int_{|z| \le R} V_R(z)^s \dd\mu(z)\right)^{\frac{p - q}{p}} \lesssim C^q.
\]
As $R \rightarrow 1$, we have $\mathbf{1}_{\{|w| \le R\}} \rightarrow 1$ on $\D$, so for every $S(x, t)$,
\[
  \mu^{(R)}(\D) = \int_{\D} \mathbf{1}_{\{|w| \le R\}} \dd\mu(w) \rightarrow \mu(\D)
  \qquad\text{and}\qquad
  \mu^{(R)}\bigl(S(x, t)\bigr) = \int_{S(x, t)} \mathbf{1}_{\{|w| \le R\}} \dd\mu(w) \rightarrow \mu\bigl(S(x, t)\bigr).
\]
Hence, by the monotone convergence theorem, for every $z \in \D$ with $x = \arg z$ and $t = 1 - |z|$,
\[
  V_R(z)
  = \mu^{(R)}(\D)^{\frac{1}{p-1}} + \int_t^{1/4} \mu^{(R)}\bigl(S(x, u)\bigr)^{\frac{1}{p-1}} \frac{\dd u}{u}
  \longrightarrow \mu(\D)^{\frac{1}{p-1}} + \int_t^{1/4} \mu\bigl(S(x, u)\bigr)^{\frac{1}{p-1}} \frac{\dd u}{u}
  = V(z).
\]
Since $s > 0$, it follows that for every $z \in \D$,
\[
  0 \le \mathbf{1}_{\{|z| \le R\}} V_R(z)^s \rightarrow V(z)^s \qquad \text{as } R \rightarrow 1.
\]
Applying the monotone convergence theorem again gives
\[
  \int_{\D} V(z)^s \dd\mu(z)
  = \lim_{R \rightarrow 1} \int_{\D} \mathbf{1}_{\{|z| \le R\}} V_R(z)^s \dd\mu(z)
  = \lim_{R \rightarrow 1} \int_{|z| \le R} V_R(z)^s \dd\mu(z)
  \lesssim C^{\frac{pq}{p-q}} < \infty,
\]
which proves \eqref{eq:box-sub}.

When $q = 1$, Fubini's theorem gives
\[
  \int_{\D} (Tg)(z) \dd\mu(z)
  = \int_{\D} g(a)\, \mu(S_a)\, (1 - |a|^2)^{-2} \dd A(a).
\]
By Lemma~\ref{lem:domination} and $L^p$--$L^{\frac{p}{p-1}}$ duality on $(\D, (1 - |a|^2)^{-2}\dd A(a))$, $J_\mu : B_p \to L^1(\mu)$ is bounded if and only if
\[
  \int_{\D} \mu(S_a)^{\frac{p}{p-1}} (1 - |a|^2)^{-2} \dd A(a) < \infty.
\]
Since the integral over $\{1 - |a| > 1/4\}$ equals a finite positive constant times $\mu(\D)^{\frac{p}{p-1}}$, this holds if and only if \eqref{eq:box-q1} holds.
\end{proof}

\section{The Case $p \le q < \infty$}

In this section, we establish the comparison and covering estimates used for $p \le q < \infty$; the first lemma will also be used when $q = 1$. For any $b > 0$ and any finite positive Borel measure $\mu$ on $\D$, define the smooth  function
\[
  m_b(z) = (1 - |z|^2)^b \int_{\D} \frac{\dd\mu(w)}{|1 - \bar z w|^b}, \qquad z \in \D.
\]
Observe that $m_1(z) = (1 - |z|^2)(\mathcal{C}\mu)(z)$ and $m_2(z) = (1 - |z|^2)(\mathcal{P}\mu)(z)$, and since $\frac{p}{p-1} - 2 = \frac{2 - p}{p - 1}$, we have
\begin{align*}
  m_1(z)^{\frac{p}{p-1}} (1 - |z|^2)^{-2} &= \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}}, \\
  m_2(z)^{\frac{p}{p-1}} (1 - |z|^2)^{-2} &= \bigl(\mathcal{P}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}}.
\end{align*}
The following lemma provides a comparison between $\mu(S_z)$ and $m_b(z)$.

\begin{lemma}\label{lem:weighted-comp}
Let $1 < p < \infty$, and let $\mu$ be a finite positive Borel measure on $\D$. Suppose $b > 0$ and $\ell \ge 0$ satisfy $\frac{bp}{p-1} > \max\{1, \ell\}$. Choose a real number $L$ with $\max\{1, \ell\} < L < \frac{bp}{p-1}$ and set $\varepsilon = b - \frac{p-1}{p} L > 0$. Then, for every $a \in \D$ and $0 < u \le 1$,
\begin{align}\label{eq:E-comp}
  &\left(\int_{\{1 - |z| \le u\}} \frac{m_b(z)^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)^{\frac{p-1}{p}}\nonumber \\
  \lesssim& \int_1^\infty v^{-\varepsilon} \left(\int_{\{1 - |z| \le \min\{8vu, 1\}\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)^{\frac{p-1}{p}} \frac{\dd v}{v}.
\end{align}
The implicit constant depends only on $p,b,\ell$ and $L$.
\end{lemma}

\begin{proof}
Let $z = (1 - t)e^{ix}$ with $0 < t \le 1/4$. By \eqref{eq:D-equiv}, there exists an absolute constant $C_0 \ge 1$ such that for every $w \in \D$, we have $w \in S(x, vt)$ whenever $v \ge C_0 |1 - \bar z w|/t$. Moreover, $C_0 |1 - \bar z w|/t \ge 1$. Therefore
\begin{equation*}
  \left(\frac{1 - |z|^2}{|1 - \bar z w|}\right)^b\lesssim \left(\frac{t}{C_0 |1 - \bar z w|}\right)^b= b \int_{C_0 |1 - \bar z w|/t}^\infty v^{-b} \frac{\dd v}{v} \le b \int_1^\infty v^{-b} \mathbf{1}_{S(x, vt)}(w) \frac{\dd v}{v}.
\end{equation*}
Integrating gives
\begin{equation}\label{eq:mb-layer}
  m_b(z) \lesssim \int_1^\infty v^{-b} \mu\bigl(S(x, vt)\bigr) \frac{\dd v}{v}.
\end{equation}
For $t=1-|z|>1/4$, the same estimate follows from $m_b(z)\asymp\mu(\D)$ and $S(x,vt)=\D$ for all $v\geq 1$.

Fix $v \ge 1$. We claim that
\begin{align}\label{eq:v-shift}
  &\int_{\{1 - |z| \le u\}} \frac{\mu(S(\arg z, v(1 - |z|)))^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}\nonumber \\
  \lesssim& v^L \int_{\{1 - |z| \le \min\{8vu, 1\}\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}.
\end{align}
To prove \eqref{eq:v-shift}, consider the region where $t = 1 - |z| \le u$ and $s = vt \le 1/8$ . Assume $d(x, y) \le \frac{\pi s}{16}$ and let $w \in S(x, s)$. Then
\[
  1 - |w| \le s < 2s
  \qquad\text{and}\qquad
  d(\arg w, x) \le \frac{\pi s}{16}.
\]
By the triangle inequality for $d$,
\[
  d(\arg w, y)
  \le d(\arg w, x) + d(x, y)
  \le \frac{\pi s}{16} + \frac{\pi s}{16}
  = \frac{\pi(2s)}{16}.
\]
Hence $w \in S(y, 2s)$, which gives $S(x, s) \subseteq S(y, 2s)$.
 The required angular integral estimate is
\begin{equation}\label{eq:ang-shift}
  \frac{1}{s} \int_{d(x, y) \le \frac{\pi s}{16}} \bigl|1 - \bar a (1 - s/v)e^{ix}\bigr|^{-\ell} \dd x
  \lesssim v^{L - 1} \bigl|1 - \bar a (1 - 2s)e^{iy}\bigr|^{-\ell}.
\end{equation}
For $(1 - |a|) + d(\arg a, y) \ge 4s$, estimate \eqref{eq:D-equiv} gives
\[
  \bigl|1 - \bar a (1 - s/v)e^{ix}\bigr| \asymp (1 - |a|) + d(\arg a, y) \asymp \bigl|1 - \bar a (1 - 2s)e^{iy}\bigr|
\]
whenever $d(x, y) \le \frac{\pi s}{16}$. Together with $v^{L - 1} \ge 1$, this proves \eqref{eq:ang-shift} in the present case. For $(1 - |a|) + d(\arg a, y) < 4s$, estimate \eqref{eq:D-equiv} yields 
\begin{equation*}
|1 - \bar a (1 - 2s)e^{iy}| \asymp s
\end{equation*}
and
\begin{equation*}
|1 - \bar a (1 - s/v)e^{ix}| \gtrsim s/v + d(\arg a, x).
\end{equation*}
Furthermore, $d(\arg a, x) \le 4s + \frac{\pi s}{16} < 5s$. Thus
\begin{equation*}
  \frac{1}{s} \int_{d(x, y) \le \frac{\pi s}{16}} \bigl|1 - \bar a (1 - s/v)e^{ix}\bigr|^{-\ell} \dd x
  \lesssim s^{-\ell} \int_0^5 (v^{-1} + r)^{-\ell} \dd r.
\end{equation*}
When $0 \le \ell < 1$, the integral is $O(1) \le v^{L - 1}$. In the case $\ell = 1$, it is $O(\log(e v)) \lesssim v^{L - 1}$ since $L > 1$. For $\ell > 1$, it is $O(v^{\ell - 1}) \le v^{L - 1}$ since $L > \ell$. This proves \eqref{eq:ang-shift}.

Averaging gives
\begin{equation*}
\mu(S(x,s))^{\frac{p}{p-1}}
  \lesssim
  \frac{1}{s}
  \int_{d(x,y)\leq\frac{\pi s}{16}}
  \mu(S(y,2s))^{\frac{p}{p-1}}\dd y.
\end{equation*}
By Fubini's theorem and \eqref{eq:ang-shift},
\begin{align*}
  &\int_{\{1 - |z| \le \min\{u, 1/(8v)\}\}} \frac{\mu(S(\arg z, v(1 - |z|)))^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2} \\
  \lesssim& v \int_0^{\min\{vu, 1/8\}} \int_{\T} \left(\frac{1}{s} \int_{d(x, y) \le \frac{\pi s}{16}} \mu(S(y, 2s))^{\frac{p}{p-1}} \dd y\right) \frac{\dd x}{|1 - \bar a (1 - s/v)e^{ix}|^\ell} \frac{\dd s}{s^2} \\
  =& v \int_0^{\min\{vu, 1/8\}} \int_{\T} \mu(S(y, 2s))^{\frac{p}{p-1}} \left(\frac{1}{s} \int_{d(x, y) \le \frac{\pi s}{16}} \frac{\dd x}{|1 - \bar a (1 - s/v)e^{ix}|^\ell}\right) \dd y\, \frac{\dd s}{s^2} \\
  \lesssim& v^L \int_0^{\min\{vu, 1/8\}} \int_{\T} \frac{\mu(S(y, 2s))^{\frac{p}{p-1}}}{|1 - \bar a (1 - 2s)e^{iy}|^\ell} \dd y\, \frac{\dd s}{s^2} \\
  \asymp& v^L \int_{\{1 - |z| \le \min\{2vu, 1/4\}\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}.
\end{align*}
For the remaining range $1/(8v) < t \le \min\{u, 1/4\}$, the estimate $\mu(S(x, vt)) \le \mu(\D)$ and the condition $L > \max\{1, \ell\}$ yield
\begin{equation*}
  \int_{\T} \bigl|1 - \bar a (1 - t)e^{ix}\bigr|^{-\ell} \dd x
  \lesssim \int_0^\pi (t + r)^{-\ell} \dd r
  \lesssim t^{1 - L}.
\end{equation*}
Integrating gives
\[
  C \mu(\D)^{\frac{p}{p-1}} \int_{1/(8v)}^{1/4} t^{-L - 1} \dd t
  \lesssim v^L \mu(\D)^{\frac{p}{p-1}}.
\]
Whenever this range is nonempty we have $u > 1/(8v)$, and hence $8vu > 1$. Thus 
\begin{equation*}
\{1-|z|>1/4\}\subseteq \{1-|z|\leq\min\{8vu,1\}\}.
\end{equation*}
Moreover, $S_z=\D$ on the region $1-|z|>1/4$, and therefore
\[
  \int_{\{1-|z|>1/4\}}
  \frac{\mu(S_z)^{\frac{p}{p-1}}}
       {|1-\bar a z|^\ell}
  \frac{\dd A(z)}{(1-|z|^2)^2}
  \asymp \mu(\D)^{\frac{p}{p-1}}.
\]
Similarly, if $u > 1/4$, then $8vu > 1$ and $S(\arg z, v(1 - |z|)) = \D$ for $1 - |z| > 1/4$, so
\[
  \int_{\{1/4 < 1 - |z| \le u\}}
  \frac{\mu\bigl(S(\arg z, v(1 - |z|))\bigr)^{\frac{p}{p-1}}}
       {|1 - \bar a z|^\ell}
  \frac{\dd A(z)}{(1 - |z|^2)^2}
  \lesssim \mu(\D)^{\frac{p}{p-1}}
  \asymp \int_{\{1 - |z| > 1/4\}}
  \frac{\mu(S_z)^{\frac{p}{p-1}}}
       {|1 - \bar a z|^\ell}
  \frac{\dd A(z)}{(1 - |z|^2)^2}.
\]
Thus \eqref{eq:v-shift} holds.

By Minkowski's integral inequality, \eqref{eq:mb-layer}, and \eqref{eq:v-shift},
\begin{align*}
  &\left(\int_{\{1 - |z| \le u\}} \frac{m_b(z)^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)^{\frac{p-1}{p}} \\
  \lesssim& \int_1^\infty v^{-b} \left(\int_{\{1 - |z| \le u\}} \frac{\mu(S(\arg z, v(1 - |z|)))^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)^{\frac{p-1}{p}} \frac{\dd v}{v} \\
  \lesssim& \int_1^\infty v^{-b + \frac{p-1}{p}L} \left(\int_{\{1 - |z| \le \min\{8vu, 1\}\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^\ell} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)^{\frac{p-1}{p}} \frac{\dd v}{v},
\end{align*}
which is \eqref{eq:E-comp} since $\varepsilon = b - \frac{p-1}{p}L > 0$.
\end{proof}

We now pass from the narrow-box condition to the pointwise potential condition.

\begin{lemma}\label{lem:box-to-point}
Let $1 < p \le q < \infty$, and let $\mu$ be a nonzero finite positive Borel measure on $\D$. Set $\theta = \frac{p(q-1)}{q(p-1)} \ge 1$, and let $b > 0$ satisfy $\frac{bp}{p-1} > \max\{1, b\theta\}$.
\begin{enumerate}
  \item Suppose
  \begin{equation}\label{eq:box-hyp}
    M_1 := \sup_{I \subset \T} \frac{1}{\mu(S(I))^\theta} \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) < \infty.
  \end{equation}
  Then
  \begin{equation}\label{eq:point-concl}
    \sup_{a \in \D} \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^{-\theta} \int_{\D} \frac{m_b(z)^{\frac{p}{p-1}}}{|1 - \bar a z|^{b\theta}} \frac{\dd A(z)}{(1 - |z|^2)^2} < \infty.
  \end{equation}
  \item Suppose \eqref{eq:box-hyp} holds and
  \[
    \lim_{|I| \to 0} \frac{1}{\mu(S(I))^\theta} \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) = 0.
  \]
  Then
  \begin{equation}\label{eq:point-vanish}
    \lim_{u \to 0} \sup_{a \in \D} \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^{-\theta} \int_{\{1 - |z| \le u\}} \frac{m_b(z)^{\frac{p}{p-1}}}{|1 - \bar a z|^{b\theta}} \frac{\dd A(z)}{(1 - |z|^2)^2} = 0.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $a \in \D$. For $t > 0$, set $B_t = S(\arg a, C_0 t)$ with a large constant $C_0 \ge 1$. By \eqref{eq:D-equiv}, if $|1 - \bar a z| < t$, then $1 - |a| < t$, $1 - |z| < t$, and $d(\arg z, \arg a) \lesssim t$, so $S_z \subseteq B_t$ once $C_0$ is large enough. When $C_0 t > 1/4$, we have $B_t = \D$, so $S_z \subseteq B_t$ holds directly. Using
\[
  |1 - \bar a z|^{-b\theta} = b\theta \int_{|1 - \bar a z|}^\infty t^{-b\theta} \frac{\dd t}{t}
\]
and Fubini's theorem, we get for every $0 < u \le 1$,
\begin{align}\label{eq:E-slice}
  &\int_{\{1 - |z| \le u\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^{b\theta}} \frac{\dd A(z)}{(1 - |z|^2)^2}\nonumber \\
  &= b\theta \int_{1 - |a|}^\infty t^{-b\theta} \left(\int_{\{1 - |z| \le u,\; |1 - \bar a z| < t\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)\right) \frac{\dd t}{t}.
\end{align}
For $t \ge 1 - |a|$ and $w \in B_t$, \eqref{eq:D-equiv} gives $|1 - \bar a w| \lesssim t$. This also holds when $B_t = \D$, since then $t > 1/(4C_0)$. Hence
\[
  t^{-b}\mu(B_t)
  \lesssim \int_{B_t} \frac{\dd\mu(w)}{|1 - \bar a w|^b}
  \le \int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}.
\]
By Fubini's theorem,
\begin{align*}
  \int_{1 - |a|}^\infty t^{-b}\mu(B_t) \frac{\dd t}{t}
  &= \int_{\D} \left(\int_{\{t \ge 1 - |a| : w \in B_t\}} t^{-b} \frac{\dd t}{t}\right) \dd\mu(w) \\
  &\lesssim \int_{\D} \left(\int_{c |1 - \bar a w|}^\infty t^{-b} \frac{\dd t}{t}\right) \dd\mu(w)
   \asymp \int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}.
\end{align*}
Since $\theta \ge 1$, for any $v \in [1 - |a|, \infty]$ we have
\begin{align*}
  \int_{1 - |a|}^v \bigl(t^{-b}\mu(B_t)\bigr)^\theta \frac{\dd t}{t}
  &\le \left(\sup_{t \ge 1 - |a|} t^{-b}\mu(B_t)\right)^{\theta - 1} \int_{1 - |a|}^\infty t^{-b}\mu(B_t) \frac{\dd t}{t} \\
  &\lesssim \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^\theta.
\end{align*}
Since $S_z \subseteq B_t$ whenever $|1 - \bar a z| < t$, \eqref{eq:box-hyp} gives
\[
  \int_{\{|1 - \bar a z| < t\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \le \int_{\{z \in \D : S_z \subseteq B_t\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \le M_1 \mu(B_t)^\theta,
\]
Taking $v = \infty$ above yields
\begin{equation}\label{eq:R-bdd}
  \int_{\D} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^{b\theta}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  \lesssim M_1 \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^\theta.
\end{equation}
Applying Lemma~\ref{lem:weighted-comp} with $\ell = b\theta$ and $u = 1$ gives \eqref{eq:point-concl}.
For part (2), fix $\eta > 0$ and pick $0 < v < 1/(4C_0)$ so that for every arc $I \subset \T$ with $|I| \le C_0 v$,
\[
  \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) \le \eta\, \mu(S(I))^\theta.
\]
Set
\[
  J(u) = \int_{\{1 - |z| \le u\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z),
\]
which is finite by \eqref{eq:box-hyp} with $I = \T$. With $v_a = \max\{1 - |a|, v\}$, splitting \eqref{eq:E-slice} at $t = v_a$ gives
\begin{align*}
  &\int_{\{1 - |z| \le u\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^{b\theta}} \frac{\dd A(z)}{(1 - |z|^2)^2} \\
  \le{}& b\theta\, \eta \int_{1 - |a|}^{v_a} \bigl(t^{-b}\mu(B_t)\bigr)^\theta \frac{\dd t}{t}
     + b\theta\, J(u) \int_{v_a}^\infty t^{-b\theta} \frac{\dd t}{t} \\
  \lesssim{}& \eta \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^\theta
     + b\theta\, J(u) \int_v^\infty t^{-b\theta} \frac{\dd t}{t}.
\end{align*}
which is finite by \eqref{eq:box-hyp} with $I = \T$. Using
\[
  \int_v^\infty t^{-b\theta} \frac{\dd t}{t} = (b\theta)^{-1} v^{-b\theta}
  \qquad\text{and}\qquad
  \int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b} \ge 2^{-b} \mu(\D),
\]
we combine the two ranges to get
\[
  \sup_{a \in \D} \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^{-\theta}
  \int_{\{1 - |z| \le u\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{|1 - \bar a z|^{b\theta}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  \lesssim \eta + v^{-b\theta} \mu(\D)^{-\theta} J(u).
\]
As $u \to 0$, we have $J(u) \to 0$ by dominated convergence; letting $\eta \to 0$ shows that the left-hand side tends to $0$.

By Lemma~\ref{lem:weighted-comp} with $\ell = b\theta$ and \eqref{eq:R-bdd}, the integrand in $v$ has an integrable upper bound, so dominated convergence as $u \to 0$ gives \eqref{eq:point-vanish}.

\end{proof}

\begin{lemma}\label{lem:smooth-cover}
Let $1 < p \le q < \infty$, put $\theta = \frac{p(q-1)}{q(p-1)} \ge 1$, let $b > 0$, and let $\mu$ be a nonzero finite positive Borel measure on $\D$. For an arc $I \subset \T$ with center $e^{ix}$, set $a_I = (1 - |I|)e^{ix}$ if $0 < |I| \le 1/4$, and $a_I = 0$ if $|I| > 1/4$.
\begin{enumerate}
  \item If \eqref{eq:point-concl} holds, then
  \begin{equation}\label{eq:L-from-Q}
    \sup_{I \subset \T} \frac{1}{m_b(a_I)^\theta} \int_{S(I)} \frac{m_b(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) < \infty.
  \end{equation}
  Moreover, if \eqref{eq:point-vanish} holds, then
  \begin{equation}\label{eq:L-vanish}
    \lim_{|I| \to 0} \frac{1}{m_b(a_I)^\theta} \int_{S(I)} \frac{m_b(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) = 0.
  \end{equation}
  \item Fix $0 < u \le 1/20$, and put
  \[
    M_u = \sup_{\substack{I \subset \T \\ |I| \le 5u}} \frac{1}{m_b(a_I)^\theta} \int_{S(I)} \frac{m_b(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z).
  \]
  If $M_u < \infty$, then for every nonnegative measurable function $g \in L^{\frac{q}{q-1}}(\mu)$,
  \begin{equation}\label{eq:cover-est}
    \int_{\{1 - |z| \le u\}} \left(\int_{S_z} g \dd\mu\right)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
    \lesssim M_u \left(\int_{\D} g^{\frac{q}{q-1}} \dd\mu\right)^\theta.
  \end{equation}
  If \eqref{eq:L-from-Q} holds with supremum $M < \infty$, then \eqref{eq:cover-est} holds on all of $\D$ with $M$ in place of $M_u$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (1), take any arc $I \subset \T$ and any $z \in S(I)$. By \eqref{eq:D-equiv}, we have $|1 - \bar a_I z| \lesssim 1 - |a_I|^2$, and this holds for $|I| > 1/4$ as well since $a_I = 0$. Thus $|1 - \bar a_I z|^{-b\theta} \gtrsim (1 - |a_I|^2)^{-b\theta}$ on $S(I)$. 
Hence
\[
  \frac{1}{m_b(a_I)^\theta} \int_{S(I)} \frac{m_b(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \lesssim \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a_I w|^b}\right)^{-\theta} \int_{S(I)} \frac{m_b(z)^{\frac{p}{p-1}}}{|1 - \bar a_I z|^{b\theta}} \frac{\dd A(z)}{(1 - |z|^2)^2}.
\]
Because $S(I) \subseteq \{1 - |z| \le u\}$ whenever $|I| \le u$, \eqref{eq:point-concl} implies \eqref{eq:L-from-Q} and \eqref{eq:point-vanish} implies \eqref{eq:L-vanish}.

For part (2), set
\[
  G(z) = \int_{S_z} g \dd\mu
  \qquad\text{and}\qquad
  \dd\nu_b(z) = m_b(z)^{\frac{p}{p-1}} (1 - |z|^2)^{-2} \dd A(z).
\]
Fix $\varepsilon \in (0, u)$. For $y > 0$, consider the set
\[
  E_y = \{z \in \D : \varepsilon \le 1 - |z| \le u,\; G(z) > y\, m_b(z)\}.
\]
Assume $E_y \neq \emptyset$. For $z \in E_y$, set
\[
  J_z = \left\{x : d(x, \arg z) \le \frac{\pi}{16}(1 - |z|)\right\}.
\]
Choose $z_1 \in E_y$ with $h_1 = 1 - |z_1| > \frac{1}{2}\sup_{z \in E_y}(1 - |z|)$, put $B_1 = S_{z_1} = S(x_1, h_1)$, and remove all $z \in E_y$ with $J_z \cap J_{z_1} \neq \emptyset$. Continuing this way, we get finitely many boxes $B_j = S(x_j, h_j)$ with disjoint arcs $J_{z_j}$, because $|J_{z_j}| = \frac{\pi}{8}h_j \ge \frac{\pi}{8}\varepsilon$.

Let $I_j \subset \T$ be the arc of length $5h_j$ centered at $e^{ix_j}$, and set $5B_j = S(I_j)$. Every $z \in E_y$ removed with $z_j$ satisfies $1 - |z| \le 2h_j$ and $d(\arg z, x_j) \le \frac{3\pi}{16}h_j$, so $E_y \subseteq \bigcup_j 5B_j$.
 
Let $I_j \subset \T$ be the arc centered at $e^{ix_j}$ with $|I_j| = 5h_j$, so $5B_j = S(I_j)$ and $a_{I_j} = (1 - 5h_j)e^{ix_j}$. Since $1 - |a_{I_j}|^2 \asymp h_j \asymp 1 - |z_j|^2$ and $|1 - \bar a_{I_j} w| \asymp |1 - \bar z_j w|$ by \eqref{eq:D-equiv}, we have
\[
  m_b(a_{I_j})
  = (1 - |a_{I_j}|^2)^b \int_{\D} \frac{\dd\mu(w)}{|1 - \bar a_{I_j} w|^b}
  \asymp (1 - |z_j|^2)^b \int_{\D} \frac{\dd\mu(w)}{|1 - \bar z_j w|^b}
  = m_b(z_j).
\]
Since $|I_j| = 5h_j \le 5u$,
\[
  \nu_b(E_y)
  \le \sum_j \nu_b(5B_j)
  \le M_u \sum_j m_b(a_{I_j})^\theta
  \lesssim M_u \sum_j m_b(z_j)^\theta.
\]
For $w \in B_j = S_{z_j}$, \eqref{eq:D-equiv} gives $|1 - \bar z_j w| \lesssim 1 - |z_j|^2$, so there is a constant $\kappa > 0$ such that
\[
  m_b(z_j)
  = (1 - |z_j|^2)^b \int_{\D} \frac{\dd\mu(w)}{|1 - \bar z_j w|^b}
  \ge (1 - |z_j|^2)^b \int_{B_j} \frac{\dd\mu(w)}{|1 - \bar z_j w|^b}
  \ge 2\kappa\, \mu(B_j).
\]
Since $z_j \in E_y$,
\[
  G(z_j) > y\, m_b(z_j) \ge 2\kappa y\, \mu(B_j).
\]
Thus

\begin{align*}
  G(z_j)
  &= \int_{B_j \cap \{g \le \kappa y\}} g \dd\mu + \int_{B_j \cap \{g > \kappa y\}} g \dd\mu \\
  &\le \kappa y \mu(B_j) + \int_{B_j \cap \{g > \kappa y\}} g \dd\mu \\
  &< \frac{1}{2} G(z_j) + \int_{B_j \cap \{g > \kappa y\}} g \dd\mu,
\end{align*}
which implies
\[
  m_b(z_j) < \frac{G(z_j)}{y} \le \frac{2}{y} \int_{B_j \cap \{g > \kappa y\}} g \dd\mu.
\]
Since the boxes $B_j$ are pairwise disjoint and $\theta \ge 1$, we have $\sum_j a_j^\theta \le (\sum_j a_j)^\theta$ for $a_j \ge 0$, and hence
\begin{align*}
  \nu_b(E_y)
  &\lesssim M_u \sum_j \left(\frac{1}{y} \int_{B_j \cap \{g > \kappa y\}} g \dd\mu\right)^\theta \\
  &\le M_u\, y^{-\theta} \left(\sum_j \int_{B_j \cap \{g > \kappa y\}} g \dd\mu\right)^\theta
   \le M_u\, y^{-\theta} \left(\int_{\{g > \kappa y\}} g \dd\mu\right)^\theta.
\end{align*}
We can get $\frac{p}{p-1} - \theta = \frac{\theta}{q-1}$. By Fubini's theorem,
\begin{align*}
  \int_{\{\varepsilon \le 1 - |z| \le u\}} G(z)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  &= \int_{\{\varepsilon \le 1 - |z| \le u\}} \left(\frac{G(z)}{m_b(z)}\right)^{\frac{p}{p-1}} \dd\nu_b(z) \\
  &= \frac{p}{p-1} \int_0^\infty y^{\frac{p}{p-1} - 1} \nu_b(E_y) \dd y \\
  &\lesssim M_u \int_0^\infty y^{\frac{p}{p-1} - \theta} \left(\int_{\{g > \kappa y\}} g \dd\mu\right)^\theta \frac{\dd y}{y} \\
  &= M_u \int_0^\infty \left(y^{\frac{1}{q-1}} \int_{\{g > \kappa y\}} g \dd\mu\right)^\theta \frac{\dd y}{y}.
\end{align*}
Since $\theta \ge 1$, Minkowski's inequality  yields
\begin{align*}
  \left(\int_0^\infty \left(y^{\frac{1}{q-1}} \int_{\{g > \kappa y\}} g \dd\mu\right)^\theta \frac{\dd y}{y}\right)^{1/\theta}
  &\le \int_{\D} g(z) \left(\int_0^{g(z)/\kappa} y^{\frac{\theta}{q-1}} \frac{\dd y}{y}\right)^{1/\theta} \dd\mu(z) \\
  &= \left(\frac{q - 1}{\theta}\right)^{1/\theta} \kappa^{-\frac{1}{q-1}} \int_{\D} g(z)^{1 + \frac{1}{q-1}} \dd\mu(z) \\
  &\lesssim \int_{\D} g(z)^{\frac{q}{q-1}} \dd\mu(z).
\end{align*}
By monotone convergence as $\varepsilon \to 0$, this gives \eqref{eq:cover-est}.

Now let \eqref{eq:L-from-Q} hold with supremum $M < \infty$. On $\{1 - |z| \le 1/20\}$, \eqref{eq:cover-est} applies with $M_{1/20} \le M$. On $\{1 - |z| > 1/20\}$, H\"older's inequality gives
\[
  G(z)^{\frac{p}{p-1}}
  \le \mu(\D)^{\frac{p}{q(p-1)}} \left(\int_{\D} g^{\frac{q}{q-1}} \dd\mu\right)^\theta.
\]
Taking $I = \T$ in \eqref{eq:L-from-Q} gives $m_b(0) = \mu(\D)$, and since $m_b(z) \asymp \mu(\D)$ for $|z| \le 1/2$,
\[
  M \ge \frac{1}{\mu(\D)^\theta} \int_{\{|z| \le 1/2\}} \frac{m_b(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \gtrsim \mu(\D)^{\frac{p}{q(p-1)}}.
\]
Combining the two regions yields \eqref{eq:cover-est} on $\D$ with $M$ in place of $M_u$.
\end{proof}

\begin{lemma}\label{lem:box-diag}
Let $1 < p \le q < \infty$, and let $\mu$ be a finite positive Borel measure on $\D$. Set $\theta = \frac{p(q-1)}{q(p-1)} \ge 1$.
\begin{enumerate}
  \item $J_\mu : B_p \to L^q(\mu)$ is bounded if and only if
  \begin{equation}\label{eq:box-diag}
    \sup_{I \subset \T} \frac{1}{\mu(S(I))^\theta} \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) < \infty,
  \end{equation}
  or equivalently,
  \begin{equation}\label{eq:box-loc-sweep}
    \sup_{I \subset \T} \frac{1}{\mu(S(I))^\theta} \int_{\D} \bigl(\mathcal{P}(\mathbf{1}_{S(I)}\mu)(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) < \infty.
  \end{equation}
  \item $J_\mu : B_p \to L^q(\mu)$ is compact if and only if
  \begin{equation}\label{eq:box-diag-comp}
    \lim_{|I| \to 0} \frac{1}{\mu(S(I))^\theta} \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) = 0,
  \end{equation}
  or equivalently,
  \begin{equation}\label{eq:box-loc-sweep-comp}
    \lim_{|I| \to 0} \frac{1}{\mu(S(I))^\theta} \int_{\D} \bigl(\mathcal{P}(\mathbf{1}_{S(I)}\mu)(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) = 0.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
If $\mu \equiv 0$, all statements hold trivially, so assume $\mu(\D) > 0$. For any nonnegative measurable functions $h$ on $\D$ and $g \in L^{\frac{q}{q-1}}(\mu)$, Fubini's theorem gives
\[
  \int_{\D} (Th)(z)\, g(z) \dd\mu(z)
  = \int_{\D} h(a) \left(\int_{S_a} g \dd\mu\right) (1 - |a|^2)^{-2} \dd A(a).
\]
By $L^p$--$L^{\frac{p}{p-1}}$ duality on $(\D, (1 - |a|^2)^{-2} \dd A(a))$ and $L^q(\mu)$--$L^{\frac{q}{q-1}}(\mu)$ duality, \eqref{eq:T-bdd} holds for all nonnegative $h$ if and only if there is $C > 0$ such that
\begin{equation}\label{eq:dual-q}
  \int_{\D} \left(\int_{S_z} g \dd\mu\right)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  \le C \left(\int_{\D} g^{\frac{q}{q-1}} \dd\mu\right)^\theta
\end{equation}
for all nonnegative $g \in L^{\frac{q}{q-1}}(\mu)$. By Lemma~\ref{lem:domination}, $J_\mu : B_p \to L^q(\mu)$ is bounded if and only if \eqref{eq:dual-q} holds, or equivalently if and only if \eqref{eq:dual-q} holds with $\int_{S_z} g \dd\mu$ replaced by $\int_{\D} \frac{(1 - |z|^2)^2}{|1 - \bar z w|^2} g(w) \dd\mu(w)$.

Assume $J_\mu$ is bounded, so \eqref{eq:dual-q} holds. For any arc $I \subset \T$ with $\mu(S(I)) > 0$, put $g = \mathbf{1}_{S(I)}$. Then $\int_{\D} g^{\frac{q}{q-1}} \dd\mu = \mu(S(I))$ and $\int_{S_z} g \dd\mu = \mu(S_z)$ whenever $S_z \subseteq S(I)$. Putting this $g$ into \eqref{eq:dual-q} yields
\[
  \frac{1}{\mu(S(I))^\theta} \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) \le C,
\]
which gives \eqref{eq:box-diag}. Putting $g = \mathbf{1}_{S(I)}$ into the dual inequality for $T_2$ gives
\[
  \frac{1}{\mu(S(I))^\theta} \int_{\D} \bigl(\mathcal{P}(\mathbf{1}_{S(I)}\mu)(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) \le C',
\]
which gives \eqref{eq:box-loc-sweep}.

Next, whenever $S_z \subseteq S(I)$, \eqref{eq:D-equiv} gives $|1 - \bar z w| \lesssim 1 - |z|^2$ for all $w \in S_z$, so $(1 - |z|^2)\mathcal{P}(\mathbf{1}_{S(I)}\mu)(z) \gtrsim \mu(S_z)$. Therefore
\begin{equation}\label{eq:loc-dom}
  \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \lesssim \int_{\D} \bigl(\mathcal{P}(\mathbf{1}_{S(I)}\mu)(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z).
\end{equation}
Hence \eqref{eq:box-loc-sweep} implies \eqref{eq:box-diag}. Now suppose \eqref{eq:box-diag} holds. Pick $b > \frac{p - 1}{p}$. Then $\frac{bp}{p-1} > 1$ and
\[
  \frac{bp}{p-1} - b\theta = \frac{bp}{p-1}\left(1 - \frac{q-1}{q}\right) = \frac{bp}{q(p-1)} > 0,
\]
so Lemma~\ref{lem:box-to-point}(1) gives \eqref{eq:point-concl}, and Lemma~\ref{lem:smooth-cover}(1)--(2) gives \eqref{eq:dual-q}. Thus $J_\mu$ is bounded, proving part (1).

For part (2), we first show that \eqref{eq:box-diag-comp} implies \eqref{eq:box-diag}. Pick $\delta \in (0, 1/4]$ and $K > 0$ such that the ratio in \eqref{eq:box-diag} is at most $K$ for $|I| \le \delta$. If $\delta < |I| \le 1/4$ and $\mu(S(I)) > 0$, divide the base arc of $S(I)$ into $N = \lceil 2|I|/\delta \rceil$ equal subarcs, and let $S(I_i)$ for $1 \le i < N$ be the boxes over adjacent pairs, so $|I_i| \le \delta$ and $S(I_i) \subseteq S(I)$. Every $z$ with $S_z \subseteq S(I)$ and $1 - |z| \le \delta/3$ satisfies $S_z \subseteq S(I_i)$ for some $i$, so
\begin{align*}
  \int_{\{S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  &\le \sum_{i=1}^{N-1} \int_{\{S_z \subseteq S(I_i)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) \\
  &\quad + \int_{\{S_z \subseteq S(I),\; 1 - |z| > \delta/3\}} \frac{\mu(S(I))^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) \\
  &\le \Bigl(K(N - 1) + C_{p,\delta}\mu(\D)^{\frac{p}{q(p-1)}}\Bigr)\mu(S(I))^\theta.
\end{align*}
For $|I| > 1/4$, we have $S(I) = \D$. Pick arcs $J_1, \dots, J_{N_0} \subset \T$ of length $1/4$ with centers spaced by $\frac{\pi}{64}$. Every $z$ with $1 - |z| \le 1/8$ satisfies $S_z \subseteq S(J_j)$ for some $j$, so
\begin{align*}
  \int_{\D} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  &\le \sum_{j=1}^{N_0} \int_{\{S_z \subseteq S(J_j)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) \\
  &\quad + \int_{\{1 - |z| > 1/8\}} \frac{\mu(\D)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) \\
  &\lesssim \left(N_0 + \mu(\D)^{\frac{p}{q(p-1)}}\right) \mu(\D)^\theta.
\end{align*}
Thus \eqref{eq:box-diag} holds. By \eqref{eq:loc-dom}, \eqref{eq:box-loc-sweep-comp} implies \eqref{eq:box-diag-comp} and hence \eqref{eq:box-diag}.

Set $\mu_u = \mathbf{1}_{\{1 - |z| \le u\}}\mu$ for $0 < u \le 1$. If $J_\mu$ is compact, then by Lemmas~\ref{lem:tail} and~\ref{lem:domination} and duality, the best constant $C(u)$ in \eqref{eq:dual-q} for $\mu_u$ satisfies $\lim_{u \to 0} C(u) = 0$. For any arc $I \subset \T$ with $|I| \le u \le 1/4$ and $\mu(S(I)) > 0$, we have $\mu_u(S(I)) = \mu(S(I))$ and $\mu_u(S_z) = \mu(S_z)$ whenever $S_z \subseteq S(I)$. Taking $g = \mathbf{1}_{S(I)}$ in \eqref{eq:dual-q} for $\mu_u$ gives
\[
  \sup_{\substack{I \subset \T \\ |I| \le u}} \frac{1}{\mu(S(I))^\theta}
  \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \le C(u) \to 0
\]
as $u \to 0$, which proves \eqref{eq:box-diag-comp}. Taking $g = \mathbf{1}_{S(I)}$ in the dual inequality for $T_2$ and $\mu_u$ gives \eqref{eq:box-loc-sweep-comp}.

Conversely, suppose \eqref{eq:box-diag-comp} holds, so \eqref{eq:box-diag} also holds. Pick $b > \frac{p - 1}{p}$. By Lemma~\ref{lem:box-to-point}(2) and Lemma~\ref{lem:smooth-cover}(1), we have \eqref{eq:L-vanish}, so $M_v \to 0$ as $v \to 0$. Fix $0 < v \le 1/20$. For $0 < u \le 1$ and nonnegative $g \in L^{\frac{q}{q-1}}(\mu_u)$, extend $g$ by $0$ outside $\{1 - |z| \le u\}$. On $\{1 - |z| \le v\}$, \eqref{eq:cover-est} gives
\[
  \int_{\{1 - |z| \le v\}} \left(\int_{S_z} g \dd\mu_u\right)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  \lesssim M_v \left(\int_{\D} g^{\frac{q}{q-1}} \dd\mu_u\right)^\theta.
\]
On $\{1 - |z| > v\}$, H\"older's inequality gives
\[
  \left(\int_{S_z} g \dd\mu_u\right)^{\frac{p}{p-1}}
  \le \mu_u(\D)^{\frac{p}{q(p-1)}} \left(\int_{\D} g^{\frac{q}{q-1}} \dd\mu_u\right)^\theta.
\]
Hence
\begin{align}\label{eq:tail-split}
  \int_{\D} \left(\int_{S_z} g \dd\mu_u\right)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  &\lesssim \left(M_v + \mu_u(\D)^{\frac{p}{q(p-1)}} \int_{\{1 - |z| > v\}} \frac{\dd A(z)}{(1 - |z|^2)^2}\right) \nonumber \\
  &\quad \times \left(\int_{\D} g^{\frac{q}{q-1}} \dd\mu_u\right)^\theta.
\end{align}
By duality and Lemma~\ref{lem:domination},
\[
  \sup_{\|f\|_{B_p} \le 1} \int_{\{1 - |z| \le u\}} |f(z)|^q \dd\mu(z)
  \lesssim \left(M_v + \mu_u(\D)^{\frac{p}{q(p-1)}} \int_{\{1 - |z| > v\}} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)^{\frac{q(p-1)}{p}}.
\]
Letting $u \to 0$ gives $\mu_u(\D) \to 0$, and then letting $v \to 0$ gives $M_v \to 0$. By Lemma~\ref{lem:tail}, $J_\mu$ is compact.
\end{proof}

The following Carleson-box criterion for $p < q < \infty$ is known \cite{ARS02, GP06}, so we omit its proof.

\begin{lemma}[\cite{ARS02, GP06}]\label{lem:box-super}
Let $1 < p < q < \infty$, and let $\mu$ be a finite positive Borel measure on $\D$.
\begin{enumerate}
  \item If
  \begin{equation}\label{eq:box-super}
    A := \sup_{I \subset \T} \mu\bigl(S(I)\bigr) \left(\log \frac{e}{|I|}\right)^{\frac{q(p-1)}{p}} < \infty,
  \end{equation}
  then \eqref{eq:box-diag} holds, so $J_\mu : B_p \to L^q(\mu)$ is bounded.
  \item If
  \begin{equation}\label{eq:box-super-comp}
    \lim_{|I| \to 0} \mu\bigl(S(I)\bigr) \left(\log \frac{e}{|I|}\right)^{\frac{q(p-1)}{p}} = 0,
  \end{equation}
  then \eqref{eq:box-diag-comp} holds, so $J_\mu : B_p \to L^q(\mu)$ is compact.
\end{enumerate}
\end{lemma}

\section{Proofs of Theorems~\ref{thm:main-analytic} and \ref{thm:Tg-Mg}}

We now prove Theorems~\ref{thm:main-analytic} and \ref{thm:Tg-Mg} and give a radial example showing that boundedness does not force compactness for $q \ge p$.

\begin{proof}[Proof of Theorem~\ref{thm:main-analytic}]
If $\mu \equiv 0$, then $J_\mu \equiv 0$ is bounded and compact. Assume therefore that $\mu(\D) > 0$. We treat the three ranges $q = p$, $0 < q < p$, and $p < q < \infty$ in order.

\noindent (1) Suppose $q = p$. Then we have $\theta = \frac{p(p-1)}{p(p-1)} = 1$. Recall that
\[
  m_1(z) = (1 - |z|^2)(\mathcal{C}\mu)(z),
  \qquad
  m_2(z) = (1 - |z|^2)(\mathcal{P}\mu)(z),
\]
and since $\frac{p}{p-1} - 2 = \frac{2 - p}{p - 1}$,
\begin{align*}
  \frac{m_1(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2}
  &= \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}}, \\
  \frac{m_2(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2}
  &= \bigl(\mathcal{P}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}}.
\end{align*}
For both $b = 1$ and $b = 2$, we have $\frac{bp}{p-1} > b = \max\{1, b\theta\}$, so Lemma~\ref{lem:box-to-point} applies with $b = 1$ and $b = 2$. For $b = 2$, we have
\begin{align*}
  &\frac{1}{(\mathcal{P}\mu)(a)} \int_{\{1 - |z| \le u\}} \frac{1 - |a|^2}{|1 - \bar a z|^2} \bigl(\mathcal{P}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) \\
  ={}& \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^2}\right)^{-1} \int_{\{1 - |z| \le u\}} \frac{m_2(z)^{\frac{p}{p-1}}}{|1 - \bar a z|^2} \frac{\dd A(z)}{(1 - |z|^2)^2}.
\end{align*}
For $b = 1$, we have directly
\begin{align*}
  &\frac{1}{(\mathcal{C}\mu)(a)} \int_{\{1 - |z| \le u\}} \frac{1}{|1 - \bar a z|} \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z) \\
  ={}& \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|}\right)^{-1} \int_{\{1 - |z| \le u\}} \frac{m_1(z)^{\frac{p}{p-1}}}{|1 - \bar a z|} \frac{\dd A(z)}{(1 - |z|^2)^2}.
\end{align*}
Thus \eqref{eq:point-concl} with $b = 2$ and $b = 1$ is exactly \eqref{eq:main-qp-sweep} and \eqref{eq:main-qp-cauchy}, and \eqref{eq:point-vanish} with $b = 2$ and $b = 1$ is exactly \eqref{eq:main-qp-comp} and \eqref{eq:main-qp-comp-cauchy}.

Suppose first that $J_\mu : B_p \to L^p(\mu)$ is bounded. By Lemma~\ref{lem:box-diag}(1),
\[
  \sup_{I \subset \T} \frac{1}{\mu(S(I))} \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) < \infty.
\]
By Lemma~\ref{lem:box-to-point}(1) with $\theta = 1$ and $b = 2, 1$,
\[
  \sup_{a \in \D} \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^{-1} \int_{\D} \frac{m_b(z)^{\frac{p}{p-1}}}{|1 - \bar a z|^b} \frac{\dd A(z)}{(1 - |z|^2)^2} < \infty.
\]
Thus \eqref{eq:main-qp-sweep} and \eqref{eq:main-qp-cauchy} hold.

Conversely, suppose \eqref{eq:main-qp-sweep} or \eqref{eq:main-qp-cauchy} holds. Then \eqref{eq:point-concl} holds for $b = 2$ or $b = 1$. By Lemma~\ref{lem:smooth-cover}(1),
\[
  M := \sup_{I \subset \T} \frac{1}{m_b(a_I)} \int_{S(I)} \frac{m_b(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) < \infty.
\]
By Lemma~\ref{lem:smooth-cover}(2) on $\D$, for every nonnegative $g \in L^{\frac{p}{p-1}}(\mu)$,
\[
  \int_{\D} \left(\int_{S_z} g \dd\mu\right)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  \lesssim M \int_{\D} g^{\frac{p}{p-1}} \dd\mu.
\]
Hence, for any nonnegative measurable function $h$ on $\D$ and any nonnegative $g \in L^{\frac{p}{p-1}}(\mu)$, Fubini's theorem and H\"older's inequality give
\begin{align*}
  \int_{\D} (Th)(z)\, g(z) \dd\mu(z)
  &= \int_{\D} h(a) \left(\int_{S_a} g \dd\mu\right) (1 - |a|^2)^{-2} \dd A(a) \\
  &\le \left(\int_{\D} h(a)^p (1 - |a|^2)^{-2} \dd A(a)\right)^{\frac{1}{p}} \\
  &\quad \times \left(\int_{\D} \left(\int_{S_a} g \dd\mu\right)^{\frac{p}{p-1}} (1 - |a|^2)^{-2} \dd A(a)\right)^{\frac{p-1}{p}} \\
  &\lesssim M^{\frac{p-1}{p}} \left(\int_{\D} h(a)^p (1 - |a|^2)^{-2} \dd A(a)\right)^{\frac{1}{p}}
     \left(\int_{\D} g^{\frac{p}{p-1}} \dd\mu\right)^{\frac{p-1}{p}}.
\end{align*}
By duality, \eqref{eq:T-bdd} holds for $q = p$. By Lemma~\ref{lem:domination}, $J_\mu : B_p \to L^p(\mu)$ is bounded.

Now suppose $J_\mu : B_p \to L^p(\mu)$ is compact. Then $J_\mu$ is bounded, so \eqref{eq:box-diag} holds. By Lemma~\ref{lem:box-diag}(2),
\[
  \lim_{|I| \to 0} \frac{1}{\mu(S(I))} \int_{\{z \in \D : S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) = 0.
\]
Applying Lemma~\ref{lem:box-to-point}(2) with $\theta = 1$ and $b \in \{1, 2\}$ yields
\[
  \lim_{u \to 0} \sup_{a \in \D} \left(\int_{\D} \frac{\dd\mu(w)}{|1 - \bar a w|^b}\right)^{-1} \int_{\{1 - |z| \le u\}} \frac{m_b(z)^{\frac{p}{p-1}}}{|1 - \bar a z|^b} \frac{\dd A(z)}{(1 - |z|^2)^2} = 0,
\]
which gives \eqref{eq:main-qp-comp} and \eqref{eq:main-qp-comp-cauchy}.

For the converse, suppose $J_\mu$ is bounded and either \eqref{eq:main-qp-comp} or \eqref{eq:main-qp-comp-cauchy} holds, so \eqref{eq:point-vanish} is satisfied for $b = 2$ or $b = 1$.
By Lemma~\ref{lem:smooth-cover}(1),
\[
  M_v := \sup_{\substack{I \subset \T \\ |I| \le 5v}} \frac{1}{m_b(a_I)} \int_{S(I)} \frac{m_b(z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z) \to 0
\]
as $v \to 0$. Fix $0 < v \le 1/20$, $0 < u \le 1$, and put $\mu_u = \mathbf{1}_{\{1 - |z| \le u\}}\mu$. Take $0 \le g \in L^{\frac{p}{p-1}}(\mu_u)$, extended by $0$ on $\{1 - |z| > u\}$. On $\{1 - |z| \le v\}$, Lemma~\ref{lem:smooth-cover}(2) yields
\[
  \int_{\{1 - |z| \le v\}} \left(\int_{S_z} g \dd\mu_u\right)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  \lesssim M_v \int_{\D} g^{\frac{p}{p-1}} \dd\mu_u.
\]
On $\{1 - |z| > v\}$, H\"older's inequality gives
\[
  \int_{\{1 - |z| > v\}} \left(\int_{S_z} g \dd\mu_u\right)^{\frac{p}{p-1}} \frac{\dd A(z)}{(1 - |z|^2)^2}
  \le \mu_u(\D)^{\frac{1}{p-1}} \left(\int_{\{1 - |z| > v\}} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)
      \int_{\D} g^{\frac{p}{p-1}} \dd\mu_u.
\]
By duality and Lemma~\ref{lem:domination}, for $\|f\|_{B_p} \le 1$,
\[
  \int_{\{1 - |z| \le u\}} |f(z)|^p \dd\mu(z)
  \lesssim \left(M_v + \mu_u(\D)^{\frac{1}{p-1}} \int_{\{1 - |z| > v\}} \frac{\dd A(z)}{(1 - |z|^2)^2}\right)^{p - 1}.
\]
Letting $u \to 0$ gives
\[
  \limsup_{u \to 0} \sup_{\|f\|_{B_p} \le 1} \int_{\{1 - |z| \le u\}} |f(z)|^p \dd\mu(z)
  \lesssim M_v^{p - 1}.
\]
Letting $v \to 0$ yields \eqref{eq:tail-comp}, so $J_\mu$ is compact by Lemma~\ref{lem:tail}.

\noindent (2) Suppose $0 < q < p$. By Lemma~\ref{lem:box-sub}, (a) and (b) are equivalent, and both hold if and only if \eqref{eq:box-sub} holds. Set $s = \frac{q(p-1)}{p - q} > 0$. Writing
\[
  V(z) = \mu(\D)^{\frac{1}{p-1}} + \int_{1 - |z|}^{1/4} \mu\bigl(S(\arg z, t)\bigr)^{\frac{1}{p-1}} \frac{\dd t}{t},
\]
the inequality $(a + b)^s \asymp a^s + b^s$ for $a, b \ge 0$ shows that \eqref{eq:box-sub} holds if and only if
\[
  \int_{\D} V(z)^s \dd\mu(z) < \infty.
\]
By \eqref{eq:V-cauchy} of Lemma~\ref{lem:V-basic},
\[
  V(z) \asymp \mu(\D)^{\frac{1}{p-1}} + \int_{1 - |z|}^{1} \Bigl( t\, (\mathcal{C}\mu)\bigl((1 - t)e^{i\arg z}\bigr) \Bigr)^{\frac{1}{p-1}} \frac{\dd t}{t}
\]
for every $z \in \D$, where the integral is $0$ at $z = 0$. Thus $\int_{\D} V(z)^s \dd\mu(z) < \infty$ is equivalent to \eqref{eq:main-sub-cauchy}. Hence (a), (b), and (c) are equivalent.

Now consider $q = 1$. For any nonnegative measurable function $g$ on $\D$, Fubini's theorem gives
\begin{align*}
  \int_{\D} (T_2 g)(z) \dd\mu(z)
  &= \int_{\D} \left(\int_{\D} \frac{(1 - |a|^2)^2}{|1 - \bar a z|^2} g(a)\, (1 - |a|^2)^{-2} \dd A(a)\right) \dd\mu(z) \\
  &= \int_{\D} g(a) \left((1 - |a|^2) \int_{\D} \frac{1 - |a|^2}{|1 - \bar a z|^2} \dd\mu(z)\right) (1 - |a|^2)^{-2} \dd A(a) \\
  &= \int_{\D} g(a)\, (1 - |a|^2)(\mathcal{P}\mu)(a)\, (1 - |a|^2)^{-2} \dd A(a).
\end{align*}
By Lemma~\ref{lem:domination} and $L^p$--$L^{\frac{p}{p-1}}$ duality on $(\D, (1 - |a|^2)^{-2}\dd A(a))$, $J_\mu : B_p \to L^1(\mu)$ is bounded if and only if
\[
  \int_{\D} \bigl((1 - |a|^2)(\mathcal{P}\mu)(a)\bigr)^{\frac{p}{p-1}} (1 - |a|^2)^{-2} \dd A(a) < \infty.
\]
Since $\frac{p}{p-1} - 2 = \frac{2 - p}{p - 1}$, this is exactly \eqref{eq:main-q1}.

Finally, for \eqref{eq:main-q1-cauchy}, recall that $m_1(z) = (1 - |z|^2)(\mathcal{C}\mu)(z)$. For every $z \in \D$ and $w \in S_z$, \eqref{eq:D-equiv} gives $|1 - \bar z w| \lesssim 1 - |z|^2$, and therefore
\[
  \mu(S_z) = \int_{S_z} \dd\mu(w) \lesssim (1 - |z|^2) \int_{S_z} \frac{\dd\mu(w)}{|1 - \bar z w|} \le m_1(z).
\]
Consequently,
\[
  \int_{\D} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \lesssim \int_{\D} \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z).
\]
In the reverse direction, since $\frac{p}{p-1} > 1$, we apply Lemma~\ref{lem:weighted-comp} with $b = 1$, $\ell = 0$, $u = 1$, and $1 < L < \frac{p}{p-1}$. This gives $\varepsilon = 1 - \frac{p-1}{p}L > 0$ and
\begin{align*}
  \left(\int_{\D} \bigl(\mathcal{C}\mu(z)\bigr)^{\frac{p}{p-1}} (1 - |z|^2)^{\frac{2 - p}{p - 1}} \dd A(z)\right)^{\frac{p-1}{p}}
  &\lesssim \left(\int_1^\infty v^{-\varepsilon} \frac{\dd v}{v}\right)
     \left(\int_{\D} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)\right)^{\frac{p-1}{p}} \\
  &\asymp \left(\int_{\D} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)\right)^{\frac{p-1}{p}}.
\end{align*}
Thus \eqref{eq:main-q1-cauchy} is equivalent to \eqref{eq:box-q1}, which by Lemma~\ref{lem:box-sub} is equivalent to boundedness and compactness of $J_\mu : B_p \to L^1(\mu)$. This proves part (2).

\noindent (3) Suppose $p < q < \infty$. For $a \in \D$, define
\[
  k_a(z) = \frac{\log\frac{e}{1 - \bar a z}}{\bigl(\log\frac{e}{1 - |a|^2}\bigr)^{1/p}}, \qquad z \in \D,
\]
using the principal branch of the logarithm. Then $|k_a(0)| \le 1$ and
\[
  k_a'(z) = \frac{\bar a}{\bigl(\log\frac{e}{1 - |a|^2}\bigr)^{1/p} (1 - \bar a z)}.
\]
By the Forelli--Rudin estimate \cite[Theorem 1.7]{Zhu07},
\[
  \int_{\D} |k_a'(z)|^p (1 - |z|^2)^{p - 2} \dd A(z)
  \le \frac{1}{\log\frac{e}{1 - |a|^2}} \int_{\D} \frac{(1 - |z|^2)^{p - 2}}{|1 - \bar a z|^p} \dd A(z)
  \lesssim 1,
\]
so $\sup_{a \in \D} \|k_a\|_{B_p} \lesssim 1$.

Now set $\psi(h) = (\log(e/h))^{\frac{p-1}{p}}$ for $0 < h \le 1$. Take any arc $I \subset \T$ with center $e^{ix}$ and $h = |I| \le 1/4$, and set $a = (1 - h)e^{ix}$. For every $z \in S(I)$, \eqref{eq:D-equiv} gives $|1 - \bar a z| \asymp h$. Thus
\[
  \operatorname{Re}\log\frac{e}{1 - \bar a z}
  = \log\frac{e}{|1 - \bar a z|}
  \gtrsim \log\frac{e}{h},
\]
and since $\log\frac{e}{1 - |a|^2} \asymp \log\frac{e}{h}$, we obtain
\[
  |k_a(z)| \ge \operatorname{Re} k_a(z)
  \gtrsim \frac{\log\frac{e}{h}}{\bigl(\log\frac{e}{h}\bigr)^{1/p}}
  = \psi(h), \qquad z \in S(I).
\]
Hence
\begin{equation}\label{eq:super-lower}
  \mu\bigl(S(I)\bigr) \left(\log\frac{e}{|I|}\right)^{\frac{q(p-1)}{p}}
  = \mu\bigl(S(I)\bigr) \psi(|I|)^q
  \lesssim \int_{S(I)} |k_a(z)|^q \dd\mu(z)
  \le \int_{\D} |k_a(z)|^q \dd\mu(z).
\end{equation}

If $J_\mu : B_p \to L^q(\mu)$ is bounded, then since $\|k_a\|_{B_p} \lesssim 1$,
\[
  \sup_{a \in \D} \frac{1}{\bigl(\log \frac{e}{1 - |a|^2}\bigr)^{\frac{q}{p}}} \int_{\D} \left| \log \frac{e}{1 - \bar a z} \right|^q \dd\mu(z)
  = \sup_{a \in \D} \int_{\D} |k_a(z)|^q \dd\mu(z)
  \lesssim \sup_{a \in \D} \|k_a\|_{B_p}^q < \infty,
\]
which is \eqref{eq:main-super-0}. Conversely, suppose \eqref{eq:main-super-0} holds. When $|I| \le 1/4$, \eqref{eq:super-lower} yields
\[
  \mu\bigl(S(I)\bigr) \left(\log\frac{e}{|I|}\right)^{\frac{q(p-1)}{p}} \lesssim \sup_{a \in \D} \int_{\D} |k_a(z)|^q \dd\mu(z) < \infty,
\]
while for $|I| > 1/4$ we have $S(I) = \D$ and $\mu(S(I))(\log\frac{e}{|I|})^{\frac{q(p-1)}{p}} \le \mu(\D)(\log 4e)^{\frac{q(p-1)}{p}}$. Hence \eqref{eq:box-super} is satisfied, and $J_\mu$ is bounded by Lemma~\ref{lem:box-super}(1).

For compactness, note that on $\{|z| \le r\}$, $|1 - \bar a z| \ge 1 - r$, so $k_a \to 0$ uniformly on compact subsets of $\D$ as $|a| \to 1$. If $J_\mu$ is compact, then for any $u \in (0, 1)$,
\begin{align*}
  \limsup_{|a| \to 1} \int_{\D} |k_a|^q \dd\mu
  &= \limsup_{|a| \to 1} \left(\int_{\{1 - |z| > u\}} |k_a|^q \dd\mu
     + \int_{\{1 - |z| \le u\}} |k_a|^q \dd\mu\right) \\
  &\lesssim \sup_{\|f\|_{B_p} \le 1} \int_{\{1 - |z| \le u\}} |f|^q \dd\mu.
\end{align*}
Letting $u \to 0$ via Lemma~\ref{lem:tail} gives \eqref{eq:main-super-comp}.

Conversely, assume \eqref{eq:main-super-comp} holds. For any arc $I \subset \T$ with center $e^{ix}$ and $|I| \le 1/4$, putting $a = (1 - |I|)e^{ix}$ in \eqref{eq:super-lower} gives
\[
  \mu\bigl(S(I)\bigr) \left(\log\frac{e}{|I|}\right)^{\frac{q(p-1)}{p}}
  \lesssim \int_{\D} |k_a(z)|^q \dd\mu(z) \to 0
\]
as $|I| \to 0$. Hence \eqref{eq:box-super-comp} holds, and Lemma~\ref{lem:box-super}(2) shows that $J_\mu$ is compact.
\end{proof}

\begin{proposition}\label{prop:sharp}
Let $1 < p \le q < \infty$. Define a positive Borel measure $\mu$ on $\{1 - t : 0 < t \le 1/4\}$ by
\[
  \dd\mu(1 - t) = \frac{\dd t}{t \bigl(\log(e/t)\bigr)^{1 + \frac{q(p-1)}{p}}}.
\]
Then $J_\mu : B_p \to L^q(\mu)$ is bounded but not compact.
\end{proposition}

\begin{proof}
For $0 < h \le 1/4$,
\[
  \mu\bigl(S(0, h)\bigr)
  = \int_0^h \frac{\dd t}{t \bigl(\log(e/t)\bigr)^{1 + \frac{q(p-1)}{p}}}
  = \frac{p}{q(p-1)} \left(\log\frac{e}{h}\right)^{-\frac{q(p-1)}{p}},
\]
so $\mu$ is a finite positive Borel measure on $\D$. For any arc $I \subset \T$ with $|I| \le 1/4$, either $S(I)$ misses the positive radius and $\mu(S(I)) = 0$, or $\mu(S(I)) = \mu(S(0, |I|))$.

If $q > p$, then $\mu(S(I))(\log\frac{e}{|I|})^{\frac{q(p-1)}{p}} \le \frac{p}{q(p-1)}$ for all $|I| \le 1/4$, with equality on arcs $I_h$ centered at $1$ of length $h$. By Lemma~\ref{lem:box-super}(1), \eqref{eq:super-lower}, and Theorem~\ref{thm:main-analytic}(3), $J_\mu$ is bounded and not compact.

If $q = p$ and $S(I)$ meets the positive radius with $h = |I| \le 1/4$, then every $z$ with $S_z \subseteq S(I)$ and $\mu(S_z) > 0$ has $t = 1 - |z| \le h$, $d(\arg z, 0) \le \frac{\pi t}{16}$, and $\mu(S_z) = \mu(S(0, t))$. Hence
\begin{align*}
  \int_{\{S_z \subseteq S(I)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  &\lesssim \int_0^h \left(\int_{d(\varphi, 0) \le \frac{\pi t}{16}} \dd\varphi\right) \mu(S(0, t))^{\frac{p}{p-1}} t^{-2} \dd t \\
  &\asymp \int_0^h \left(\log\frac{e}{t}\right)^{-p} \frac{\dd t}{t}
   \asymp \mu\bigl(S(I)\bigr).
\end{align*}
The same bound holds for $|I| > 1/4$. For $I_h$ centered at $1$ with $|I_h| = h \le 1/4$, every $z = (1 - t)e^{i\varphi}$ with $0 < t \le h/2$ and $d(\varphi, 0) \le \frac{\pi t}{16}$ satisfies $S_z \subseteq S(0, h)$, so
\[
  \int_{\{S_z \subseteq S(I_h)\}} \frac{\mu(S_z)^{\frac{p}{p-1}}}{(1 - |z|^2)^2} \dd A(z)
  \gtrsim \int_0^{h/2} \left(\log\frac{e}{t}\right)^{-p} \frac{\dd t}{t}
  \asymp \mu\bigl(S(I_h)\bigr).
\]
By Lemma~\ref{lem:box-diag}, $J_\mu : B_p \to L^p(\mu)$ is bounded and not compact.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Tg-Mg}]
(1) The case $g' \equiv 0$ is trivial. Assume $g' \not\equiv 0$, so $\mu_{g,q}(\D) > 0$, and $\mu_{g,q}(\D) < \infty$ holds if and only if $g \in B_q$. For every $f \in B_p$, we have $(T_g f)(0) = 0$ and $(T_g f)' = f g'$, hence
\begin{equation}\label{eq:Tg-isometry}
  \|T_g f\|_{B_q}^q
  = \int_{\D} |f(z)|^q |g'(z)|^q (1 - |z|^2)^{q - 2} \dd A(z)
  = \|J_{\mu_{g,q}} f\|_{L^q(\mu_{g,q})}^q.
\end{equation}
Thus $T_g : B_p \to B_q$ is bounded if and only if $J_{\mu_{g,q}} : B_p \to L^q(\mu_{g,q})$ is bounded. By linearity and \eqref{eq:Tg-isometry},
\[
  \|T_g f_1 - T_g f_2\|_{B_q} = \|f_1 - f_2\|_{L^q(\mu_{g,q})}, \qquad f_1, f_2 \in B_p.
\]
Since both $B_q$ and $L^q(\mu_{g,q})$ are Banach spaces \cite{Zhu07}, a sequence $\{T_g f_{n_k}\}$ converges in $B_q$ if and only if $\{f_{n_k}\}$ converges in $L^q(\mu_{g,q})$. Hence $T_g$ is compact if and only if $J_{\mu_{g,q}}$ is compact. Applying Theorem~\ref{thm:main-analytic} to $\mu = \mu_{g,q}$ gives parts (1)(a), (1)(b), and (1)(c).

\noindent (2) Assume $g' \not\equiv 0$ and set $\dd\omega(z) = (1 - |z|^2)^{p - 2} \dd A(z)$. Since $(M_g f)(0) = g(0)f(0)$ and $(M_g f)' = g f' + g' f$, if $g \in H^\infty$ and $T_g : B_p \to B_p$ is bounded, then Minkowski's inequality in $\C \oplus_p L^p(\D, \dd\omega)$ yields
\begin{align*}
  \|M_g f\|_{B_p}
  &= \bigl(|g(0) f(0)|^p + \|g f' + g' f\|_{L^p(\dd\omega)}^p\bigr)^{1/p} \\
  &\le \|g\|_\infty \|f\|_{B_p} + \|T_g f\|_{B_p}
   \le \bigl(\|g\|_\infty + \|T_g\|\bigr) \|f\|_{B_p},
\end{align*}
so $M_g : B_p \to B_p$ is bounded.

Conversely, suppose $M_g : B_p \to B_p$ is bounded. Then $g = M_g 1 \in B_p$. Since point evaluations $\delta_a(f) = f(a)$ are nonzero bounded functionals on $B_p$ \cite{Zhu07} and $M_g^* \delta_a = g(a)\delta_a$, we have
\[
  |g(a)| \le \|M_g^*\| = \|M_g\|, \qquad a \in \D,
\]
so $g \in H^\infty$. From $g' f = (M_g f)' - g f'$, Minkowski's inequality in $L^p(\D, \dd\omega)$ gives
\[
  \|T_g f\|_{B_p}
  = \|g' f\|_{L^p(\dd\omega)}
  \le \|M_g f\|_{B_p} + \|g\|_\infty \|f\|_{B_p}
  \le \bigl(\|M_g\| + \|g\|_\infty\bigr) \|f\|_{B_p}.
\]
Thus $T_g : B_p \to B_p$ is bounded, and part (1)(a) together with Lemma~\ref{lem:box-diag}(1) yields the stated conditions on $\mu_{g,p}$.
\end{proof}

\section*{Declarations}

\noindent\textbf{Funding.} This work was supported by the National
Natural Science Foundation of China (Grant No.~12371131).

\medskip

\noindent\textbf{Conflict of interest.} The authors declare no
competing interests.

\medskip

\noindent\textbf{Data availability.} Data sharing is not applicable
for this article as no datasets were generated or analyzed during the
current study.

\medskip

\noindent\textbf{Use of Generative-AI tools declaration.} During the
preparation of this work, the authors used an artificial-intelligence
tool for language editing, \LaTeX{} formatting and local mathematical
reasoning. All mathematical content was written, checked, and approved
by the authors, who take full responsibility for the content of the
paper.

\bigskip



\begin{thebibliography}{99}

\bibitem{Arc05}
N.~Arcozzi,
\emph{Carleson measures for analytic Besov spaces: the upper triangle case},
J. Inequal. Pure Appl. Math. \textbf{6} (2005), no.~1, Article 13.

\bibitem{ARS02}
N.~Arcozzi, R.~Rochberg, and E.~Sawyer,
\emph{Carleson measures for analytic Besov spaces},
Rev. Mat. Iberoamericana \textbf{18} (2002), no.~2, 443--510.

\bibitem{ARS06}
N.~Arcozzi, R.~Rochberg, and E.~Sawyer,
\emph{Carleson measures and interpolating sequences for Besov spaces on complex balls},
Mem. Amer. Math. Soc. \textbf{182} (2006), no.~859.

\bibitem{ARS07}
N.~Arcozzi, R.~Rochberg, and E.~Sawyer,
\emph{The characterization of the Carleson measures for analytic Besov spaces: a simple proof},
in Complex and Harmonic Analysis, DEStech Publications, Lancaster, PA, 2007, pp.~167--177.

\bibitem{ARSW11}
N.~Arcozzi, R.~Rochberg, E.~T.~Sawyer, and B.~D.~Wick,
\emph{The Dirichlet space: a survey},
New York J. Math. \textbf{17a} (2011), 45--86.

\bibitem{COV06}
C.~Cascante, J.~M.~Ortega, and I.~E.~Verbitsky,
\emph{On $L^p$--$L^q$ trace inequalities},
J. London Math. Soc. (2) \textbf{74} (2006), no.~2, 497--511.

\bibitem{GP06}
D.~Girela and J.~\'A.~Pel\'aez,
\emph{Carleson measures, multipliers and integration operators for spaces of Dirichlet type},
J. Funct. Anal. \textbf{241} (2006), no.~1, 334--358.

\bibitem{KV99}
N.~J.~Kalton and I.~E.~Verbitsky,
\emph{Nonlinear equations and weighted norm inequalities},
Trans. Amer. Math. Soc. \textbf{351} (1999), no.~9, 3441--3497; preprint \href{https://arxiv.org/abs/math/9709212}{arXiv:math/9709212}.

\bibitem{Ste80}
D.~A.~Stegenga,
\emph{Multipliers of the Dirichlet space},
Illinois J. Math. \textbf{24} (1980), no.~1, 113--139.

\bibitem{Zhu07}
K.~Zhu,
\emph{Operator Theory in Function Spaces}, 2nd ed.,
Mathematical Surveys and Monographs, vol.~138, Amer. Math. Soc., Providence, RI, 2007.

\end{thebibliography}
\end{document}